\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{73c5ce7217517ccdb6ba9ffeeee58d86cfc373c3cde3151cf223ebc40b16da2f}
\newcommand{\revB}{7252d9fc6460d8ef7cab0d83c63c8841ce0731c4301e68c9000f0a72d417ce47}
\newcommand{\revC}{5265f72f72bdddc594d884401b518dab64de0a1987fca18fdd310c7dfbbe6f91}
\newcommand{\revD}{d4ff74f5b84d4936cfd0dddfceaa3c5c5a3f5c5685e3ecd64f85950f5fdaf3a9}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\nset}[1]{\{0,\dots,#1-1\}}
\newcommand{\ent}[1]{[#1]}
\newcommand{\erk}[2]{\lvert #1\rvert_{#2}}
\newcommand{\units}[1]{#1^{\times}}
\newcommand{\centre}[1]{\mathrm Z(#1)}
\newcommand{\Pj}[1]{\mathrm P(#1)}
\newcommand{\Ult}{\mathcal Q}
\newcommand{\Neg}{\mathcal N}
\newcommand{\rU}{r_{\mathcal Q}}
\newcommand{\Zfree}[1]{\Z\langle X_1,\dots,X_{#1}\rangle}
\newcommand{\Vdy}{V_{\mathrm{dy}}}
\newcommand{\ulim}[1]{\lim_{#1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Type}[1]{\mathrm{Type}\ #1}
\DeclareMathOperator{\EL}{EL}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Uni}{U}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\flt}{flat}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Cent}{C}

\title{Two-generated rank-preserving envelopes and simple Kazhdan groups}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Two-generated rank-preserving envelopes and simple Kazhdan groups}

\hypersetup{
  pdftitle={Two-generated rank-preserving envelopes and simple Kazhdan groups},
  pdfauthor={Yifeng Li},
  pdfsubject={Every countable unital ring embeds unitally in a two-generated ring whose normalized Sylvester matrix ranks restrict affinely and homeomorphically to those of the original ring. Compatible dyadic matrix subrings approximate every rectangular matrix uniformly over all these ranks. The construction preserves faithfulness, matrix realizability, the centre and simplicity. Its algebra version preserves linear soficity and locally subexponential growth, answering a question of Cinel. Over any field, a sequence of countable groups with prescribed rank metrics admits simultaneous isometric embeddings into the units of a countable simple two-generated ring with unique Sylvester rank. The same groups embed with distortion at most 5/4 into an infinite simple Kazhdan group associated to that ring. The target groups can all be chosen neither sofic nor hyperlinear. The results are formalised in Lean 4.},
  pdfkeywords={Sylvester rank functions, linear sofic algebras, linear sofic groups, simple Kazhdan groups, elementary groups, Thompson's group V, hyperlinear groups, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Every countable unital ring embeds unitally in a two-generated ring whose normalized Sylvester
matrix ranks restrict affinely and homeomorphically to those of the original ring. Compatible
dyadic matrix subrings approximate every rectangular matrix uniformly over all these ranks. The
construction preserves faithfulness, matrix realizability, the centre and simplicity. Its algebra
version preserves linear soficity and locally subexponential growth, answering a question of
Cinel.

Over any field, a sequence of countable groups with prescribed rank metrics admits simultaneous
isometric embeddings into the units of a countable simple two-generated ring with unique Sylvester
rank. The same groups embed with distortion at most $5/4$ into an infinite simple Kazhdan group
associated to that ring. The target groups can all be chosen neither sofic nor hyperlinear. The
results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

Bergman proves that every countably generated unital associative algebra over a commutative ring
embeds unitally in an algebra generated by two elements \cite[Theorem~4, p.~3]{bergman2020embedding},
and the final sentence of \cite[Theorem~12, p.~6]{bergman2020embedding} gives the same conclusion for
countably generated nonunital algebras. The paper has two main results. \Cref{thm:A} embeds a countable ring in a
two-generated ring so that restriction identifies the two spaces of Sylvester ranks, with the ranks
of the target controlled by finite matrix levels over the source. \Cref{thm:B} embeds a
sequence of countable groups with prescribed rank metrics isometrically into the units of one ring
and with explicitly bounded distortion into one simple Kazhdan group. A simple ring is nonzero.

\begin{theorem}\label{thm:A}
\begin{enumerate}[label=(\arabic*)]
\item Let $k$ be a field and $A$ a $k$-algebra of countable dimension. There are a $k$-algebra $D$,
in the universe of $A$, and an injective $k$-algebra homomorphism $f\colon A\to D$ such that $D$ is infinite if $A\ne0$,
$D$ is generated by two elements as an algebra, and by two elements as a ring if $A$ is countable,
and $f$ is a rank homeomorphism with the dyadic property that preserves the centre and has the
ideal property. For every Sylvester rank $t$ on $D$, $t$ is faithful if and only if $f^*t$ is, and
$t$ is algebra-realizable over $k$ if and only if $f^*t$ is. The ring $D$ is simple, is linear
sofic over $k$, respectively has locally subexponential growth, if and only if $A$ has the same
property.
\item Let $A$ be a countable ring. There are a ring $D$, in the universe of $A$, generated by two
elements and an injective homomorphism $f\colon A\to D$ such that $D$ is infinite if $A\ne0$, $f$ is a rank homeomorphism with
the dyadic property that preserves the centre and has the ideal property, and $D$ is simple if and
only if $A$ is. For every Sylvester rank $t$ on $D$, $t$ is faithful if and only if $f^*t$ is, and
for every field $k$, $t$ is matrix-realizable over $k$ if and only if $f^*t$ is.
\item For every field $k$, no $k$-algebra generated by one element as an algebra admits an
injective $k$-algebra homomorphism from $M_2(k)$.
\end{enumerate}
\end{theorem}

The clause of the ideal property that every ideal of $A$ is
the contraction of an ideal of $D$ is Bergman's ideal extension property, which he shows for certain
free subalgebras of free algebras
\cite[Definition~5 and Corollary~6, p.~4]{bergman2020embedding}. For a field $k$ the two coordinate projections $k\times k\to k$ pull the rank of matrices over
$k$ back to two different Sylvester ranks, and there are a $k$-algebra $D$ generated by two elements
as an algebra, an injective $k$-algebra homomorphism $f\colon k\times k\to D$ and two different
Sylvester ranks on $D$ whose restrictions along $f$ are these two ranks.

In \cref{thm:B}, $B$ is a
ring, $\units i\colon\units B\to\units D$ is the map induced by $i$, $D$ and $B$ lie in the universe
of $k$, and for a rank function $t$ on a ring $R$ we put $u_t(x,y)=\erk{x-y}t$ for $x,y\in\units R$.

\begin{theorem}\label{thm:B}
Let $k$ be a field and $(G_j)_{j\in\N}$ a sequence of countable groups. For functions
$d_j\colon G_j\times G_j\to\R$ consider the assertion that there are a ring $D$, a rank function $r$ on $D$, homomorphisms $f_j\colon G_j\to\units D$, a ring
$B$, a homomorphism $i\colon B\to D$, a unit $b\in\units B$, a group $S$ in $\Type0$, a function
$e\colon S\times S\to\R$ and homomorphisms $\iota_j\colon G_j\to S$ such that:
\begin{enumerate}[label=(\arabic*)]
\item $D$ is countable, infinite, simple and generated by two elements; $r$ is the unique Sylvester
rank on $D$ and is faithful and matrix-realizable over $k$; $i$ is injective, $B$ is countable,
simple and von Neumann regular, $i^*r$ is the unique Sylvester rank on $B$ and has strict
comparison, and $i$ preserves the centre and has the dyadic property;
\item $S\cong\Pj D$; $S$ is infinite and simple, has property~(T), is generated by five elements,
and for every $m\ge2$ there is a surjective homomorphism $\EL_5(\Zfree m)\to S$;
\item $e$ is a rank metric over $k$ on $S$; $S$, $\units D$ and $\units B$ are linear sofic over
$k$, and none of them is sofic or hyperlinear; $u_r$ and $u_{i^*r}$ are rank metrics over $k$ on
$\units D$ and $\units B$, and $u_{i^*r}(x,y)=u_r(\units i(x),\units i(y))$ for $x,y\in\units B$;
\item for every $j$: $f_j=\units i\circ h_j$ for an injective homomorphism
$h_j\colon G_j\to\units B$, which is the only homomorphism $h$ with $f_j=\units i\circ h$; $f_j$ and
$\iota_j$ are injective; for all $g,h\in G_j$
\[
u_r(f_jg,f_jh)=u_{i^*r}(h_jg,h_jh)=d_j(g,h),\qquad
\tfrac8{25}\,d_j(g,h)\le e(\iota_jg,\iota_jh)\le\tfrac25\,d_j(g,h);
\]
for every $g\in G_j$ there is $a\in\units B$ with $h_j(g)=aba^{-1}b^{-1}$;
\item if $d_j(g,1)\ge1/3$ for all $j$ and all $g\ne1$, then $e(\iota_jg,1)\ge8/75$ for all $j$
and all $g\ne1$.
\end{enumerate}
This assertion holds for every sequence of rank metrics $d_j$ over $k$ on the groups $G_j$. If every
$G_j$ is linear sofic over $k$, then there are rank metrics $d_j$ over $k$ on $G_j$ with
$d_j(g,1)\ge1/3$ for all $j$ and all $g\ne1$ for which the assertion holds.
\end{theorem}

For the separation of linear sofic approximations,
Arzhantseva and P\u{a}unescu obtain $1/4$ over $\C$ \cite[Theorem~5.10, p.~12]{arzhantseva2012linear},
Stolz $1/8-\eps$ in rank length over every field \cite[Theorem~3.13, p.~10]{stolz2013properties},
and Mallahi-Karai and Mohammadi Yekta the optimal $1/2$ over $\C$, and $1$ for torsion-free groups
\cite[Theorem~A, p.~3]{mallahikarai2021optimal}.

Cinel embeds one countable linear sofic group in a finitely generated linear sofic group, without
simplicity or property~(T) \cite[Corollary~6.1.1.1, p.~76]{cinel2024linearly}, and Coulon and
Fournier-Facio embed every countable group in a two-generated simple characteristic quotient of a
torsion-free non-elementary hyperbolic group \cite[Theorem~1.5, pp.~1465--1466]{coulon2026infinite}.
SauersML states that every countable group embeds in an infinite finitely generated simple Kazhdan
group \cite[lines~14--15]{sauersml2026countable}, and every finitely generated sofic group in such a
group linear sofic over $\F_2$ \cite[lines~14--16]{sauersml2026sofichost}; SauersML's construction
embeds a finitely generated sofic group in the derived subgroup of an overgroup, places that in
$\EL_3$ of a simple crossed product with a rank model by diagonal insertion, and obtains a simple
Kazhdan group linear sofic over $\F_2$, and a second overgroup keeps the normalized Hamming distance
\cite[\S\S3 and~5]{sauersml2026envelopes}. Sauers proves that the finitely generated groups
embedding in infinite finitely generated simple Kazhdan expander limits of the groups
$\mathrm{SL}_N(\F_2)$ are the LEF groups, with one host for countably many isomorphism types
\cite[Theorem~1, p.~1, and Corollaries~3--4, p.~6]{sauers2026lef}. These results do not give
simultaneous control of arbitrary prescribed rank metrics over a specified field in the final
simple Kazhdan group. SauersML states that $\EL_3$ of a crossed product over a lamplighter group
over $\F_2$ is an infinite finitely generated simple Kazhdan group, linear sofic over $\F_2$ and
neither sofic nor hyperlinear \cite[lines~12--14]{sauersml2026simplefirst}; in the revised note
nonsoficity rests on Theorem~B of Kun and Thom \cite[p.~2]{kun2026nonsofic} and on crossed-product
results, and non-hyperlinearity on Corollary~D of Alekseev, Liu and Thom through the subgroup
$\EL_3(\F_2[N])$ \cite[lines~12--21]{sauersml2026simple}.

The non-hyperlinear witness in \cref{thm:B} is the group $\EL_3(K[V])$ of \cref{thm:E} over the group
ring of Thompson's group $V$, with $K=\Z$ or $K=\F_p$ according to the characteristic of $k$.
Chaudkhari, Juschenko and Muliarchyk prove that $V$ is sofic
\cite[Theorem~6.1, pp.~21--24]{chaudkhari2026thompson}, and Fournier-Facio uses the pointwise
stabilizer of a half in the Brin--Thompson group $nV$ to show that $nV$ is not hyperlinear if it
has property~(T) \cite[Appendix~A, Corollary~A.5 and Notation~A.6, p.~24]{sauer2026higher}.
SauersML states the elementary-group compression argument for perfect compression pairs with
coefficients in $\Z$ and in finite fields \cite[lines~11--15]{sauersml2026pair},
\cite[lines~14--25]{sauersml2026compression}, \cite[\S\S2--4]{sauersml2026compressionproof},
\cite[lines~12--16]{sauersml2026nonhyperlinear}.
Here the elementary subgroup over $K[V_0]$ is shown to be infranormal in $\EL_3(K[V])$ with a
centralizer that is not normal, for every nonzero commutative coefficient ring $K$ in $\Type0$, and
a common obstruction to finite-dimensional representations is obtained (\cref{thm:E}).
For every field $k$ some countable finitely generated Kazhdan group is linear sofic over $k$ and neither
sofic nor hyperlinear (proof of \cref{thm:E}).
For the projection estimate behind \cref{lem:normal-centralizer}, unitary maps of a group with a
spectral gap that pass a finite multiplicativity test admit projection improvement with
squared-distance coefficient $2+\eta$ for every $\eta>0$, which recovers the coefficient $9+\eta$
of the input used there; no uniform coefficient below $2$ suffices, as the group of order two shows,
where for one projection the least squared distance to the projections whose energy is at most
$\alpha$ times its trace is computed exactly for every $0<\alpha\le1/4$; and the coefficient
$2+\eta$ holds for unitary tuples along an ultrafilter whose contractions are approximated by
asymptotically commuting matrices as in \cref{thm:tuple-improvement}
(\cref{thm:projection-improvement,prop:projection-sharpness,thm:tuple-improvement}).

In the nonunital case, linear soficity and growth of $A$ are taken in the nonunital sense of
\cref{def:realizations,def:generation}. Cinel asks whether every countably dimensional linear sofic
associative algebra embeds in a finitely generated linear sofic associative algebra
\cite[Question~6.2.1, p.~81]{cinel2024linearly}; in his Definitions~2.1.1--2.1.2
\cite[p.~20]{cinel2024linearly} the embedding preserves the identity when the algebra has one.

\begin{theorem}\label{thm:C}
Let $k$ be a field in $\Type v$ and $A$ a not necessarily unital ring in $\Type u$ with a $k$-module
structure satisfying $(ca)b=c(ab)=a(cb)$, of countable dimension over $k$. There are a $k$-algebra
$D$ in $\Type{\max(u,v)}$ and an injective
multiplicative $k$-linear map $f\colon A\to D$ such that $D$ is infinite and generated by two
elements as an algebra, and by two elements as a ring if $k$ is countable; $D$ is linear sofic over
$k$ if and only if $A$ is; and $D$ has locally subexponential growth if and only if $A$ has.
Moreover, with linear soficity as in \cref{def:realizations}, every $k$-algebra $A'$ of countable
dimension that is linear sofic over $k$ admits an injective $k$-algebra homomorphism into a
$k$-algebra in the universe of $A'$ that is generated by two elements as an algebra and linear
sofic over $k$, and every $A$ as above that is linear sofic over $k$ in the nonunital sense admits
an injective multiplicative $k$-linear map into a $k$-algebra in $\Type{\max(u,v)}$ with these two
properties. Finally, for an ultrafilter $\omega$ on $\N$ and $n\colon\N\to\N$ let $\Neg_\omega$ be the
ideal of sequences $(x_i)\in\prod_iM_{n_i}(k)$ with $\ulim{\omega}\rk(x_i)/n_i=0$, the quotient read as
$0$ when $n_i=0$, and call a $k$-algebra quotient sofic if for some $\omega$ and some $n$ with
$n_i\to\infty$ it admits an injective $k$-algebra homomorphism into $\prod_iM_{n_i}(k)/\Neg_\omega$.
Every quotient sofic $k$-algebra $A'$ of countable dimension admits an injective $k$-algebra
homomorphism into a quotient sofic $k$-algebra in the universe of $A'$ generated by two elements as
an algebra, and every $A$ as above that admits, for some $\omega$ and some $n$ with $n_i\to\infty$, an
injective multiplicative $k$-linear map into $\prod_iM_{n_i}(k)/\Neg_\omega$ admits an injective
multiplicative $k$-linear map into a quotient sofic $k$-algebra in $\Type{\max(u,v)}$ generated by two
elements as an algebra.
\end{theorem}

Bokut, Chen and Mo embed every countably generated algebra over a countable field in a simple
algebra generated by two elements \cite[Theorem~3.4, p.~6]{bokut2009grobner}, with no rank
prescribed. \Cref{thm:D} embeds a countable ring with a faithful
matrix-realizable rank function in a simple von Neumann regular ring and that in a simple
two-generated ring, each with a unique Sylvester rank restricting to the given one.

Batches \texttt{B0190} and \texttt{B0191} also contain results on picture products; they are reported
in the introduction of \cite{li2026picture} and are not used here.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib, in
batches \texttt{B0187}, \texttt{B0190}, \texttt{B0191} and \texttt{B0202}
\cite{clarelab2026math,clarelab2026mathB0190,clarelab2026mathB0191,clarelab2027mathB0202} and in four
Lake projects of \cite{li2026math}. \Cref{app:lean} gives the commits and
the declarations of every numbered statement.

\section{Ranks and finite models}\label{sec:defs}

Rings are associative with identity, ring homomorphisms preserve the identity, and $\N$ contains
$0$. For $a,b\in\N$, $M_{a,b}(R)$ is the set of matrices over $R$ with rows indexed by $\nset a$ and
columns by $\nset b$; $a=0$ or $b=0$ is allowed, $M_a(R)=M_{a,a}(R)$, and $\ent x\in M_{1,1}(R)$ is
the matrix with entry $x$. Ring homomorphisms act on matrices entrywise. For $X\in M_{a,b}(R)$ and
$Y\in M_{c,d}(R)$ the matrices $X\oplus Y$ and $\left(\begin{smallmatrix}X&C\\0&Y\end{smallmatrix}\right)$,
$C\in M_{a,d}(R)$, lie in $M_{a+c,b+d}(R)$, the indices of $X$ coming first. Rings, modules
and groups lie in universes $\Type u$; ``in the universe of $A$'' means in the universe $\Type u$ containing $A$, $\Type0$ is
the lowest universe, and a statement naming universe levels holds for all of them.

\begin{definition}[rank functions]\label{def:ranks}
A \emph{rank function} on a ring $R$ is a family $r$ of functions $M_{a,b}(R)\to\R$, one for each
$a,b\in\N$. It is a \emph{Sylvester rank} if for all $a,b,c,d$ and all matrices of compatible sizes
\[
\begin{gathered}
r(X)\ge0,\quad r(0)=0,\quad r(\ent1)=1,\quad r(XY)\le r(X),\quad r(XY)\le r(Y),\\
r(X\oplus Y)=r(X)+r(Y),\quad r(X)+r(Y)\le r\begin{pmatrix}X&C\\0&Y\end{pmatrix}.
\end{gathered}
\]
For a ring homomorphism $f\colon A\to D$ and a rank function $r$ on $D$, $f^*r(X)=r(f(X))$. We write
$\erk xr=r(\ent x)$. The rank function $r$ is \emph{faithful} if $\erk xr=0$ implies $x=0$, and
\emph{unique} if it is a Sylvester rank and every Sylvester rank on $R$ equals $r$. It has
\emph{strict comparison} if for all $X\in M_{a,b}(R)$ and $Y\in M_{c,d}(R)$ with $r(X)<r(Y)$ there
are $P\in M_{a,c}(R)$ and $Q\in M_{d,b}(R)$ with $PYQ=X$. The ring $R$ is \emph{von Neumann
regular} if every $x\in R$ has some $y$ with $xyx=x$.
\end{definition}

The space of Sylvester ranks of $R$ carries the topology of pointwise convergence on all matrices.
For $q\in\N$ and $X\in M_{a,b}(M_q(A))$ let
$\flt X\in M_{aq,bq}(A)$ have entry $(X_{ij})_{st}$ at $(iq+s,jq+t)$.

\begin{definition}[restriction and dyadic levels]\label{def:dyadic}
Let $f\colon A\to D$ be a ring homomorphism.
\begin{enumerate}[label=(\alph*)]
\item $f$ is a \emph{rank homeomorphism} if there is a homeomorphism $\Phi$ from the space of
Sylvester ranks of $D$ onto that of $A$ with $\Phi(t)=f^*t$ for every $t$, such that for all
Sylvester ranks $r,r',t$ of $D$ and all $\lambda\in\R$ with $t=\lambda r+(1-\lambda)r'$ pointwise
one has $\Phi(t)=\lambda\Phi(r)+(1-\lambda)\Phi(r')$ pointwise.
\item $f$ \emph{preserves the centre} if $\centre D=f(\centre A)$. It has the \emph{ideal
property} if the map $I\mapsto f^{-1}(I)$ from two-sided ideals of $D$ to those of $A$ is surjective
and every nonzero two-sided ideal of $D$ contains $f(a)$ for some $a\ne0$.
\item $f$ has the \emph{dyadic property} if there are injective ring homomorphisms
$I_m\colon M_{2^m}(A)\to D$, $m\in\N$, with $I_0(\ent a)=f(a)$ and $I_{m+1}(Y\oplus Y)=I_m(Y)$,
such that for every Sylvester rank $t$ of $D$, all $m,a,b$ and all $X\in M_{a,b}(M_{2^m}(A))$
\[
t(I_mX)=2^{-m}f^*t(\flt X),
\]
and such that
\[
\forall a,b\ \ \forall X\in M_{a,b}(D)\ \ \forall\eps>0\ \ \exists m_0\ \ \forall m\ge m_0\ \
\exists Y\in M_{a,b}(M_{2^m}(A))\ \ \forall t\ \text{Sylvester}:\quad t(X-I_mY)<\eps.
\]
\end{enumerate}
\end{definition}

Let $k$ be a field, $\omega$ an ultrafilter on $\N$ and $n\colon\N\to\N$ with $n_i>0$ for all $i$. A
sequence $Z_i\in M_{n_i}(k)$ is \emph{negligible} if $\rk(Z_i)/n_i\to0$ along $\omega$. For maps
$\theta_i\colon R\to M_{n_i}(k)$ and $X\in M_{a,b}(R)$ let
$\theta_i(X)$ be the matrix with rows indexed by $\nset a\times\nset{n_i}$ and columns by
$\nset b\times\nset{n_i}$ whose entry at $((p,s),(q,t))$ is $\theta_i(X_{pq})_{st}$.

\begin{definition}[realizations and linear soficity of algebras]\label{def:realizations}
A rank function $r$ on a ring $R$ is \emph{matrix-realizable over $k$} if there are $\omega$, $n$
and $\theta_i$ as above such that for all $x,y\in R$ the sequences
\[
\theta_i(x+y)-\theta_i(x)-\theta_i(y),\qquad\theta_i(xy)-\theta_i(x)\theta_i(y),\qquad
\theta_i(1)-I_{n_i}
\]
are negligible and $\ulim{\omega}\rk(\theta_i(X))/n_i=r(X)$ for all $a,b$ and $X\in M_{a,b}(R)$. For a
$k$-algebra $R$, $r$ is \emph{algebra-realizable over $k$} if moreover $\theta_i(cx)-c\,\theta_i(x)$
is negligible for all $c\in k$ and $x\in R$. A $k$-algebra $R$ is \emph{linear sofic over $k$} if
there are $\omega$, $n$ and $\theta_i$ for which the three displayed sequences and
$\theta_i(cx)-c\,\theta_i(x)$ are negligible for all $c,x,y$ and, for each $x\ne0$,
$\rk(\theta_i(x))/n_i$ does not tend to $0$ along $\omega$. A
nonunital ring $A$ with a $k$-module structure is \emph{linear sofic over $k$} if the same holds
without the condition on $\theta_i(1)$.
\end{definition}

\begin{definition}[generation and growth]\label{def:generation}
A ring $D$ is \emph{generated by $m$ elements} if the image of some $g\colon\nset m\to D$
generates $D$ as a subring with identity, and a $k$-algebra $D$ is \emph{generated by $m$ elements
as an algebra} if such an image generates it as a $k$-algebra. A
$k$-module $A$ has \emph{countable dimension} if some sequence $(a_i)_{i\in\N}$ in $A$ spans it. A
$k$-algebra $A$ has \emph{locally subexponential growth} if for every finitely generated
$k$-subspace $W$ and every real $\eps>0$ there is a real $C$ with $\dim_k(k1+W)^n\le Ce^{\eps n}$
for all $n\in\N$. For a possibly nonunital ring $A$ with a $k$-module structure put
$W_0=0$ and
$W_{n+1}=W+\spn_k\{xy:x\in W,\ y\in W_n\}$; then $A$ has \emph{locally subexponential growth} if
the same holds with $\dim_kW_n$ in place of $\dim_k(k1+W)^n$.
\end{definition}

\section{Reading coefficients from two generators}\label{sec:code}

This section builds the targets of \cref{thm:A}. O'Meara, Vinsonhaler and Wickless embed every
countable ring, preserving the identity, in a ring generated by two elements, through infinite
column-finite matrices over the given ring and a matrix lemma \cite{omeara1989identity}, as Bergman
describes \cite[pp.~2 and~9]{bergman2020embedding}. A family $(e_{ij})_{i,j\in J}$ in a ring is a \emph{system of matrix units} if $e_{ab}e_{cd}$ equals
$e_{ad}$ for $b=c$ and $0$ for $b\ne c$.

\begin{lemma}\label{lem:finitary}
Let $R$ be a ring.
\begin{enumerate}[label=(\alph*)]
\item If $r$ is a Sylvester rank on $R$ and $(e_{ij})_{i,j\in\nset q}$ is a system of matrix
units, then $q\,\erk{e_{ii}}r\le1$ for every $i$.
\item If $p\ne0$ and for every $n\in\N$ some system of matrix units
$(e_{ij})_{i,j\in\nset{n+1}}$ in $R$ has $e_{00}=p$, then $R$ has no faithful Sylvester rank.
\item If $M$ is a possibly nonunital ring with a system of matrix units $(e_{ij})_{i,j\in\N}$,
$e_{00}\ne0$, and $\varphi\colon M\to R$ is injective, additive and multiplicative, then $R$ has
no faithful Sylvester rank.
\item Let $A$ be a nonzero ring and $M_\infty(A)$ the subring without identity of the ring of
additive endomorphisms of the finitely supported functions $\N\to A$ generated by the maps sending
$x$ to the function with value $a\,x(j)$ at $i$ and $0$ elsewhere, for $i,j\in\N$ and $a\in A$. If
$\varphi\colon M_\infty(A)\to R$ is injective, additive and multiplicative, then $R$ has no faithful
Sylvester rank.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The column $u=(e_{ij})_j\in M_{q,1}(R)$ and the row $v=(e_{ji})_j\in M_{1,q}(R)$ give
$uv=\ent{e_{ii}}\oplus\dots\oplus\ent{e_{ii}}$ ($q$ summands), so $q\erk{e_{ii}}r=r(uv)\le r(u)\le1$.
(b) By (a), $(n+1)\erk pr\le1$ for all $n$, so $\erk pr=0$ while $p\ne0$. (c) Apply (b) to the $\varphi(e_{ij})$, $i,j\le n$.
(d) The generators with $a=1$ form a system of matrix units $(e_{ij})_{i,j\in\N}$ in $M_\infty(A)$,
and $e_{00}$ fixes the function with value $1$ at $0$, so $e_{00}\ne0$; apply (c).
\end{proof}

Alahmadi, Alsulami, Jain and Zelmanov \cite[Theorem~2]{alahmadi2017algebras}
embed the finitary matrices over a countably dimensional algebra of locally subexponential growth
as a left ideal of a two-generated algebra of subexponential growth.

\subsection{Four operators}\label{sec:code-operators}

Let $A$ be a ring, $A^{(\Z)}$ the right $A$-module of finitely supported functions $\Z\to A$,
$\delta_ya$ the function with value $a$ at $y$ and $0$ elsewhere, $\delta_y=\delta_y1$, and
$\mathcal E(A)$ the ring of right $A$-linear endomorphisms of $A^{(\Z)}$. An operator $F$ is
determined by the columns $F\delta_y$; write $F_{zy}=(F\delta_y)(z)$, so
$(FG)_{zy}=\sum_wF_{zw}G_{wy}$. For $d\colon\Z\to\Z$, $c\colon\Z\to A$ the weighted shift
$W(d,c)$ sends $\delta_ya$ to $\delta_{y+d(y)}c(y)a$. Put $\diag(c)=W(0,c)$,
$s(b)=\diag(y\mapsto b)$, $T_n=W(y\mapsto n,1)$ and $p_m(x)=\diag(\mathbf 1_{x+2^m\Z})$. Then $s$ is an injective ring homomorphism,
$T_ns(b)=s(b)T_n$, $T_mT_n=T_{m+n}$, $T_0=1$ and $T_n\diag(c)T_{-n}=\diag(c(\cdot-n))$. For a $k$-algebra $A$ over a commutative ring $k$, $c\in k$ acts as $s(c1_A)$.

Let $v(y)=v_2(3y+1)$, defined since $3y+1\ne0$, and $H_e=\{y:2^{e+2}\mid3(y-2^e)+1\}$. Let
$P=\diag(\mathbf 1_{\{v\text{ even}\}})$ and, for $\beta\colon\N\to A$, let
$Z_\beta\delta_y=\delta_{y+2^{e+1}}\beta_e$ for $y\in H_e$ and $Z_\beta\delta_y=0$ for
$y\notin\bigcup_eH_e$, well defined as $H_e\subseteq\{v=e\}$. Let $D_\beta$ be the subring and,
for a $k$-algebra $A$, $D_\beta^k$ the $k$-subalgebra of $\mathcal E(A)$ generated by
$T_1,T_{-1},P,Z_\beta$, the \emph{ring envelope} and the \emph{algebra envelope} of $\beta$.

\begin{lemma}\label{lem:coefficients}
Let $A$ be a ring, $\beta\colon\N\to A$ and $S$ a subring of $\mathcal E(A)$.
\begin{enumerate}[label=(\alph*)]
\item If $y\in H_e$, then $v(y)=e$ and $y+2^{e+1}\notin H_{v(y+2^{e+1})}$. For $m\in\N$, the sets
$\{y:2^m\mid3(y-t)+1\}$, $t\in\Z$, are exactly the residue classes modulo $2^m$. If
$2^m\mid3y+1$, then $2^{m+1}\mid3y+1$ if and only if $v(y)$ and $v(y+2^{m+1})$ do not both have
the parity of $m$.
\item If $T_{\pm1}\in S$, then $T_n\in S$ for all $n$. If moreover $P\in S$, then $p_m(x)\in S$
for all $m,x$. If moreover $Z_\beta\in S$, then $s(\beta_e)\in S$ for all $e$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $y\in H_e$, $3y+1=(3(y-2^e)+1)+3\cdot2^e$ gives $v(y)=e$; then $v(y+2^{e+1})=e$, and
$y,y+2^{e+1}\in H_e$ would give $2^{e+2}\mid3\cdot2^{e+1}$. With $3a+2^mb=1$,
$3(y-(x+a))+1=3(y-x)+2^mb$, so $\{y:2^m\mid3(y-t)+1\}=t-a+2^m\Z$ and $x+2^m\Z$ arises
from $t=x+a$. If $v(y)=m$, then $v(y+2^{m+1})=m$; if $v(y)=m+1$, its parity differs
from that of $m$; if $v(y)\ge m+2$, then $v(y+2^{m+1})=v_2(3\cdot2^{m+1})=m+1$.
(b) Powers give $T_n$, and then $S$ is closed under translating diagonals. Let
$Q_m=\diag(\mathbf 1_{\{v\ge m\}})$, $Q_0=1$, and $P_m=P$ or $1-P$ as $m$ is even or odd. By (a),
$Q_{m+1}=Q_m(1-P_mP_m')$ with $P_m'$ the translate of $P_m$ by $-2^{m+1}$, so $Q_m\in S$, and
$p_m(x)$ is a translate of $Q_m$ by (a). Let $q_e=\diag(\mathbf 1_{H_e})$, a residue projection
modulo $2^{e+2}$. Then $s(\beta_e)q_e=T_{-2^{e+1}}Z_\beta q_e\in S$. Exactly one of $y-t$,
$0\le t<2^{e+2}$, lies in $H_e$, so $\sum_tT_tq_eT_{-t}=1$, and as $T_t$ commutes with
$s(\beta_e)$, $s(\beta_e)=\sum_{t<2^{e+2}}T_t\,s(\beta_e)q_e\,T_{-t}\in S$.
\end{proof}

For $i,j\in\nset4$ let $e_{ij}=T_{i-j}\,p_2(j+1)$ and put
\[
U=e_{01}+e_{12}+e_{23},\qquad
V=e_{30}+C,\qquad C=e_{00}T_4e_{01}+e_{00}T_{-4}e_{02}+e_{10}Pe_{03}+e_{20}Z_\beta e_{03}.
\]

\begin{proposition}\label{prop:two-generators}
Let $A$ be a ring and $\beta\colon\N\to A$.
\begin{enumerate}[label=(\alph*)]
\item If $\beta_0=\beta_1=0$, then $D_\beta$ is the subring generated by $U,V$, hence generated by
two elements; for a $k$-algebra $A$ over a commutative ring $k$, $D_\beta^k$ is the
$k$-subalgebra generated by $U,V$, and if $k$ is a field it is generated by two elements as a
$k$-algebra.
\item If $\beta$ is surjective, then $s(A)\subseteq D_\beta$; if $A$ is a $k$-algebra over a
commutative ring $k$ and $\beta(\N)$ spans $A$, then $s(A)\subseteq D_\beta^k$. In both cases
$s$ is an injective ring, respectively $k$-algebra, homomorphism into $D_\beta$, respectively
$D_\beta^k$.
\item If $k$ is a field, $A$ a $k$-algebra, $\beta$ surjective and $\beta_0=\beta_1=0$, then
$D_\beta^k$ is generated by two elements as a ring.
\end{enumerate}
\end{proposition}

\begin{proof}
The $e_{ij}$ multiply as matrix units and, with $U,V$, lie in $D_\beta$ by
\cref{lem:coefficients}(b). Conversely, in the subring or subalgebra generated by $U,V$:
$U^3=e_{03}$ and $Ve_{03}V=e_{30}$; left multiplication by $U$ lowers the row of $e_{i0}$ and
right multiplication raises the column, giving all $e_{ij}$ and $C=V-e_{30}$; the compressions
$e_{00}Ce_{10}$, $e_{00}Ce_{20}$, $e_{01}Ce_{30}$, $e_{02}Ce_{30}$ are the corners $e_{00}Xe_{00}$
of $X=T_4,T_{-4},P,Z_\beta$. On the four classes one checks
$T_1=e_{10}+e_{21}+e_{32}+(e_{00}T_4e_{00})e_{03}$, $T_{-1}=U+e_{30}(e_{00}T_{-4}e_{00})$ and
$P=e_{00}Pe_{00}+e_{11}+e_{33}$, as $v=0,0,1$ on the classes $0,2,3$. Finally
$Z_\beta=e_{00}Z_\beta e_{00}$: on the class $1$, $v\ge2$ and the jump is divisible by $8$;
elsewhere $v<2$ and the coefficient $\beta_{v(y)}$ is one of the two initial zeros. This proves
(a). (b) follows from \cref{lem:coefficients}(b), using $k$-linearity of $s$ when $\beta(\N)$
spans. For (c), $D_\beta^k$ is the subring generated by $T_{\pm1},P,Z_\beta$ and $s(k1_A)$, and
$s(k1_A)\subseteq s(A)\subseteq D_\beta$ by (b), so $D_\beta^k=D_\beta$ and (a) applies.
\end{proof}

\subsection{Localizing columns}\label{sec:code-local}

An operator $F$ is \emph{locally constant} if for every $x\in\Z$ there are $m\in\N$ and
$g\in A^{(\Z)}$, a \emph{pattern at $x$ on level $m$}, with $F\delta_y=\sum_d\delta_{y+d}g(d)$ for
all $y\in x+2^m\Z$.

\begin{proposition}\label{prop:ideals-centre}
Let $A$ be a ring and $\beta\colon\N\to A$.
\begin{enumerate}[label=(\alph*)]
\item The locally constant operators form a subring $L(A)$ containing all $T_n$ and $s(a)$, $P$
and $Z_\beta$. Hence $D_\beta\subseteq L(A)$, and $D_\beta^k\subseteq L(A)$ for every algebra $A$
over a commutative ring $k$.
\item If $g$ is a pattern of $F$ at $x$ on level $m\le M$, $d\in\Z$, and every $d'\in\supp g$ with
$2^M\mid d'-d$ equals $d$, then $T_{-d}\,p_M(x+d)\,F\,p_M(x)=s(g(d))\,p_M(x)$.
\item If $F\in L(A)$ and $x\in\Z$, there is $m$ with $p_M(x)Fp_M(x)=s(F_{xx})p_M(x)$ for all
$M\ge m$.
\item If $S$ is a subring of $\mathcal E(A)$ with $T_{\pm1},P\in S\subseteq L(A)$ and $0\ne F\in S$,
there are $c\ne0$ in $A$, $n\in\N$ and $L_t,R_t\in S$ with $s(c)=\sum_{t<n}L_tFR_t$.
\end{enumerate}
In (e)--(g) and (j), $S$ is a subring of $\mathcal E(A)$ containing $s(A)$.
\begin{enumerate}[label=(\alph*),resume]
\item If $T_{\pm1},P,Z_\beta\in S\subseteq L(A)$, then $s\colon A\to S$ has the ideal property:
every two-sided ideal of $A$ is the preimage under $s$ of a two-sided ideal of $S$, and every
nonzero two-sided ideal of $S$ contains some $s(a)$, $a\ne0$.
\item If $S$ is simple, so is $A$. If $A$ is simple and $T_{\pm1},P\in S\subseteq L(A)$, then $S$
is simple.
\item If $T_{\pm1},P\in S$ and $S$ lies in the subring generated by $T_{\pm1},P,Z_\beta$ and
$s(A)$, then $\centre S=s(\centre A)$.
\item If $A\ne0$, then $D_\beta$ is infinite.
\item If $\beta$ is surjective, $(F_i)_{i\in J}$ is a finite family in $D_\beta$ and $x\in\Z$,
there is $p=p^2\in D_\beta$ with $ps(a)=s(a)p$, $s(a)p=0\Rightarrow a=0$ and
$pF_ip=s((F_i)_{xx})p$ for all $a\in A$ and $i\in J$.
\item If $T_{\pm1},P\in S\subseteq L(A)$, a Sylvester rank $t$ on $S$ is faithful if and only if
$s^*t$ is.
\end{enumerate}
\end{proposition}

By \cref{prop:two-generators}(b) and (a), $D_\beta$ ($\beta$ surjective) and $D_\beta^k$ ($\beta(\N)$
spanning $A$) satisfy the hypotheses on $S$ in (e)--(g) and (j).

\begin{proof}
(a) Sums take the larger level; for $FG$, a pattern $g$ of $G$ at $x$ and patterns $h_d$ of $F$ at
$x+d$ give the pattern $t\mapsto\sum_{d\in\supp g}h_d(t-d)\,g(d)$ on the largest level. $W(d,c)$
has the pattern $\delta_{d(x)}c(x)$ on any level $m$ on which $d,c$ are constant on $x+2^m\Z$: level $0$ for
$T_n,s(a)$, $v(x)+1$ for $P$, $v(x)+2$ for $Z_\beta$.
(b) Both sides vanish on $\delta_y$ for $y\notin x+2^M\Z$; otherwise $p_M(x+d)$ keeps from
$\sum_{d'}\delta_{y+d'}g(d')$ only the term $d'=d$, and $T_{-d}$ returns $\delta_yg(d)$.
(c) With a pattern $g$ on level $m_0$, $F_{xx}=g(0)$ and $N=\sum_{d\in\supp g}\abs d$, take
$m=m_0+N$: if $2^M\mid d\in\supp g$, then $\abs d\le N<2^M$, so $d=0$; apply (b).
(d) Choose $x$ with $F\delta_x\ne0$, a pattern $g$ at $x$ on level $m$, $d$ with $c=g(d)\ne0$ and
$M=m+\sum_{d'\in\supp g}\abs{d'-d}$; (b) applies as in (c), and $\sum_{t<2^M}T_tp_M(x)T_{-t}=1$ gives
$s(c)=\sum_{t<2^M}(T_tT_{-d}p_M(x+d))F(p_M(x)T_{-t})$, with factors in $S$ by \cref{lem:coefficients}(b).
(e) For an ideal $I$ of $A$, the $F\in S$ with all $F_{zy}\in I$ form an ideal $I_S$ of $S$ with
$s(a)\in I_S$ if and only if $a\in I$, and (d) puts some $s(c)$, $c\ne0$, into every nonzero ideal.
(f) If $S$ is simple, then $A\ne0$ and $I_S\in\{0,S\}$ gives $I\in\{0,A\}$. If $A$ is simple,
by (d) a nonzero ideal of $S$ contains some $s(c)$, $c\ne0$, hence $s(1)=\sum_js(x_j)s(c)s(y_j)$ for $1=\sum_jx_jcy_j$.
(g) For central $F$ and $z\ne y$, comparing $p_n(y)F$ with $Fp_n(y)$ at $(z,y)$, $n=\abs{z-y}$,
gives $F_{zy}=0$; commuting with $T_1$ and with $s(A)$ gives $F=s(F_{00})$, $F_{00}\in\centre A$.
Conversely $s(a)$, $a\in\centre A$, commutes with the generators.
(h) The $T_t\delta_0=\delta_t$ are distinct.
(i) Take $p=p_M(x)\in D_\beta$ with $M$ the maximum of $0$ and the levels of (c) for the $F_i$, so
that $p=1$ for the empty family; then $(s(a)p)_{xx}=a$.
(j) As $s$ is injective, faithfulness passes from $t$ to $s^*t$. Conversely, (d) and the
entry-rank inequalities of \cref{sec:ranks-levels} give, for $0\ne F\in S$ and $c,n$ as in (d), $0<\erk c{s^*t}=\erk{s(c)}t\le n\,\erk Ft$ when $s^*t$ is faithful.
\end{proof}

\section{Extending all ranks at once}\label{sec:ranks}

We use $\beta$, $T_d$, $s(a)$, $P$, $Z_\beta$, $H_e$, $v$ and $\delta_ya$ as in \cref{sec:code-operators},
and write $G_0,G_1,G_2,G_3$ for $T_1,T_{-1},P,Z_\beta$. A subring $S$ of $\mathcal E(A)$ is \emph{admissible for $\beta$} if it contains
$G_0,\dots,G_3$ and $s(A)$ and lies in the subring generated by them. By
\cref{lem:coefficients,prop:two-generators} $D_\beta$ is admissible when $\beta$ is surjective, and
$D_\beta^k$ is admissible when $\beta$ spans $A$ over $k$, since $c\in k$ acts as $s(c1_A)$. We keep the letter $s$ when its codomain is restricted to $S$.

\subsection{Rank calculus and dyadic levels}\label{sec:ranks-levels}

Let $r$ be a Sylvester rank on a ring $R$. The following \emph{rank calculus} is used throughout.
For finite sets $\iota,\kappa$ and $M\in R^{\iota\times\kappa}$, $r(M\circ(e\times e'))$ does not depend
on the bijections $e\colon\nset m\to\iota$, $e'\colon\nset n\to\kappa$; call it $r(M)$. For every ring homomorphism $f\colon R'\to R$,
$f^*r$ is a Sylvester rank. For $X\in M_{a,b}(R)$, $r(X)\le a$, $r(X)\le b$, $r(I_n)=n$, and
$r((X_{g(i)h(j)})_{ij})\le r(X)$ for all maps $g,h$ of index sets, with equality for bijections. The factorizations
\[
X+Y=\begin{pmatrix}I&I\end{pmatrix}(X\oplus Y)\begin{pmatrix}I\\I\end{pmatrix},\qquad
xy-x'y'=(x-x')y+x'(y-y')
\]
and $r(-X)=r(X)$ (multiplication by $-I$) give $r(\sum_{\delta\in F}M_\delta)\le\sum_{\delta\in F}r(M_\delta)$ and, applied to
$X=Y+(X-Y)$ and $Y=X+(Y-X)$,
\[
\abs{r(X)-r(Y)}\le r(X-Y)=r(Y-X);
\]
for entry ranks, $\erk xr\ge0$, $\erk0r=0$, $\erk{-x}r=\erk xr$, $\erk{xy}r\le\min(\erk xr,\erk yr)$,
$\erk{\sum_ix_i}r\le\sum_i\erk{x_i}r$, and $\erk{xy-x'y'}r$, $\erk{x+y-(x'+y')}r$ are at most
$\erk{x-x'}r+\erk{y-y'}r$. Moreover $r(\diag(M_0,\dots,M_{q-1}))=\sum_\delta r(M_\delta)$,
$r(X)\le\sum_{i,j}\erk{X_{ij}}r$, and $r(uv)\le r(u)\le1$ for $u\in M_{n,1}(R)$, $v\in M_{1,n}(R)$.
Flattening respects products, differences, $0$, $1$ and block forms; $r(\flt(X\oplus Y))=r(\flt X)+r(\flt Y)$,
$r(\flt X)+r(\flt Y)\le r\bigl(\flt\left(\begin{smallmatrix}X&C\\0&Y\end{smallmatrix}\right)\bigr)$,
$r(\flt X)\le\sum_{p,p'}r(X_{pp'})$, and $r(\flt X^{(q)})=q\,r(X)$ if $X^{(q)}\in M_{a,b}(M_q(R))$ has
entries $\diag(X_{ij},\dots,X_{ij})$.

A faithful Sylvester rank $r$ forces direct finiteness: if $ab=1$ and $c=1-ba$, then $cb=0$, so
$\left(\begin{smallmatrix}1&a\\0&c\end{smallmatrix}\right)$ is the column $(a,c)^{\mathsf T}$ times the
row $(b,1)$; the triangular inequality and the bound by the single column give $1+\erk cr\le1$,
whence $ba=1$. This applies to $B,D$ of the ring clause of \cref{thm:D}, to unital $k$-algebras
linear sofic over $k$ by \cref{lem:matrix-models}, and to $D,B$ as in \cref{thm:B}.

For $X\in M_{a,b}(M_q(A))$ and a map $U\colon M_q(A)\to D$ we write $U(X)\in M_{a,b}(D)$ for $U$
applied entrywise. For $m\in\N$ and $q=2^m$ let $C^m_j=\{y\in\Z:q\mid3(y-j)+1\}$ for $j\in\nset q$ and
\[
e^m_{ij}=T_{i-j}\,\diag(\mathbf 1_{C^m_j})\qquad(i,j\in\nset q).
\]
Write $I_m(Z)=\sum_{i,j}e^m_{ij}s(Z_{ij})$. Since $3$ is invertible modulo $q$, the sets
$C^m_j$ are the residue classes modulo $q$, and each contains a point $x^m_j$ fixed once for all.

\begin{proposition}[dyadic levels]\label{prop:levels}
\begin{enumerate}[label=(\alph*)]
\item Let $\varphi\colon A\to D$ be a ring homomorphism, $q\in\N$ and $e_{\alpha\beta}\in D$
($\alpha,\beta\in\nset q$) with $e_{\alpha\beta}e_{\gamma\delta}=e_{\alpha\delta}$ if $\beta=\gamma$
and $0$ otherwise, $\sum_\alpha e_{\alpha\alpha}=1$, and $\varphi(c)e_{\alpha\beta}=e_{\alpha\beta}\varphi(c)$
for all $c\in A$. Then $U(Z)=\sum_{\alpha,\beta}e_{\alpha\beta}\varphi(Z_{\alpha\beta})$ is a ring
homomorphism $M_q(A)\to D$. If $q\ge1$, then $q\,t(U(X))=\varphi^*t(\flt X)$ for every Sylvester rank
$t$ on $D$, all $a,b$ and all $X\in M_{a,b}(M_q(A))$.
\item For every $m$ the family $(e^m_{ij})$ satisfies the hypotheses of (a) with
$\varphi=s$, $I_0(\ent a)=s(a)$, and $I_{m+1}(Y\oplus Y)=I_m(Y)$ for $Y\in M_{2^m}(A)$. If a subring
$S$ contains $T_1,T_{-1},P$ and $s(A)$, then every $e^m_{ij}$ lies in $S$, each $I_m$ is an injective
ring homomorphism $M_{2^m}(A)\to S$, and $t(I_m(X))=2^{-m}s^*t(\flt X)$ for every Sylvester rank $t$
on $S$, all $m,a,b$ and all $X\in M_{a,b}(M_{2^m}(A))$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The product rule and the commutation give
$e_{\alpha\beta}\varphi(z)e_{\gamma\delta}\varphi(w)=[\beta=\gamma]\,e_{\alpha\delta}\varphi(zw)$. For $q>0$
fix $\alpha_0$, let $H=\varphi(\flt X)$ and let $H_\delta$ be $H$ with every entry multiplied on the left
by $e_{\delta\delta}$. The scalar matrices $e_{\delta\alpha_0}I$, $e_{\alpha_0\delta}I$ exchange $H_{\alpha_0}$
and $H_\delta$, and $\diag(H_0,\dots,H_{q-1})$ is a product $KHL$, so $t(H)=q\,t(H_{\alpha_0})$; block
matrices of the units $e_{\alpha\alpha_0}$, $e_{\alpha_0\beta}$ and their transposes carry $U(X)$ and
$H_{\alpha_0}$ into each other, which gives the rank formula.

(b) The operator $e^m_{ij}$ sends $\delta_ya$ to $\delta_{y+i-j}a$ for $y\in C^m_j$ and to $0$ otherwise, and
$T_{i-j}$ maps $C^m_j$ onto $C^m_i$; the classes partition $\Z$, so the $e^m_{ij}$ are matrix units
commuting with $s(A)$, and $e^0_{00}=1$. As $C^m_j=C^{m+1}_j\sqcup C^{m+1}_{j+q}$ and the labels $j,j+q$
have the same displacement, $e^{m+1}_{ij}+e^{m+1}_{i+q,j+q}=e^m_{ij}$ and $I_{m+1}(Y\oplus Y)=I_m(Y)$.
Each $\diag(\mathbf 1_{C^m_j})$ projects onto a residue class modulo $2^m$ and lies in $S$ by
\cref{lem:coefficients}. For $y\in C^m_j$ the \emph{column formula}
$I_m(Z)\delta_y=\sum_i\delta_{y+i-j}Z_{ij}$ has distinct positions, so $I_m(Z)\delta_{x^m_j}$ is the
column $j$ of $Z$ and $I_m$ is injective; the rank formula is (a) with $q=2^m\ge1$.
\end{proof}

Jiang~\cite[Theorem~1.1]{jiang2026uniqueness} identifies, under conditions on the weights, the rank
completion of a weighted Bratteli limit over a specified Sylvester rank with that of $M_{2^m}(R)$
under diagonal doubling. For a homeomorphism $T$ of an infinite, totally disconnected, compact
metrizable space $X$ with a full ergodic $T$-invariant probability measure $\mu$, Ara and Claramunt
prove for every field $K$ that $C_K(X)\rtimes_T\Z$ has exactly one Sylvester rank with value $\mu(U)$ on each clopen
indicator $\chi_U$ \cite[\S4, p.~14, and Proposition~4.8(ii), p.~20]{ara2019sylvester}.

\subsection{Approximation at all late levels}\label{sec:ranks-density}

Each $G_i$ is a weighted shift $\delta_y\mapsto\delta_{y+d(y)}c(y)$, with $(d,c)$ equal to $(1,1)$,
$(-1,1)$, $(0,\mathbf 1_{\{v\text{ even}\}})$ and $(2^{v+1},c_\beta)$ for $i=0,1,2,3$, where
$c_\beta(y)=\beta_{v(y)}$ if $y\in H_{v(y)}$ and $c_\beta(y)=0$ otherwise. For such $(d,c)$ and $m\in\N$
the \emph{truncation} $\tau^m(d,c)\in M_{2^m}(A)$ has entry $c(x^m_j)$ at $(i,j)$ if $i=j+d(x^m_j)$ and
$0$ otherwise; $\tau^m_i$ denotes the truncation of the pair of $G_i$. For an operator $F$ and
$Y\in M_{2^m}(A)$, the classes $j\in\nset{2^m}$ such that $F\delta_y\ne I_m(Y)\delta_y$ for some
$y\in C^m_j$ are the \emph{exceptional classes} of $F$ against $Y$.

\begin{lemma}[truncation]\label{lem:truncation}
Let $i\in\{0,1,2,3\}$. For every $m\ge1$ there is a set $B\subseteq\nset{2^m}$ with at most two
elements such that $G_i\delta_y=I_m(\tau^m_i)\delta_y$ for all $j\notin B$ and $y\in C^m_j$. For every
$m$, each row of $\tau^m_i$ has at most one nonzero entry.
\end{lemma}

\begin{proposition}[density]\label{prop:density}
Let $S$ be admissible for $\beta$.
\begin{enumerate}[label=(\alph*)]
\item For every $d\in S$ and real $\eps>0$ there is $m_0$ such that for every $m\ge m_0$ some
$X\in M_{2^m}(A)$ satisfies $\erk{d-I_m(X)}t<\eps$ for every Sylvester rank $t$ on $S$.
\item Let $D$ be a ring and $\iota_m\colon M_{2^m}(A)\to D$ ring homomorphisms for which (a) holds
with $\iota_m$ in place of $I_m$ and $D$ in place of $S$. Then for all $a,b$, $X\in M_{a,b}(D)$ and
real $\eps>0$ there is $m_0$ such that for every $m\ge m_0$ some $Y\in M_{a,b}(M_{2^m}(A))$ satisfies
$t(X-\iota_m(Y))<\eps$ for every Sylvester rank $t$ on $D$.
\item If $\beta$ is surjective, $s\colon A\to D_\beta$ has the dyadic
property; if $A$ is an algebra over a commutative ring $k$ and $\beta$ spans $A$ over $k$, so has
$s\colon A\to D_\beta^k$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of \cref{lem:truncation,prop:density}]
Put $q=2^m$ and let $y\in C^m_j$. If
\[
d(y)=d(x^m_j),\qquad c(y)=c(x^m_j),\qquad\bigl(c(x^m_j)=0\ \text{or}\ 0\le j+d(x^m_j)<q\bigr),
\]
the column formula of the proof of \cref{prop:levels} gives
$I_m(\tau^m(d,c))\delta_y=\delta_{y+d(y)}c(y)$. For $m\ge1$ these conditions hold off the following
sets:
\begin{center}
\begin{tabular}{llll}
$G_i$ & $T_1$ & $T_{-1}$, $P$ & $Z_\beta$\\
$B$ & $\{q-1\}$ & $\{0\}$ & $\{0,q/2\}$
\end{tabular}
\end{center}
For $T_{\pm1}$ the pair is constant and $0\le j\pm1<q$ off $B$. As $3y+1\equiv3j\pmod q$, for
$0<j<q$ the valuation $v(y)=v_2(j)<m$ is constant on $C^m_j$, which settles $P$. For
$j\notin\{0,q/2\}$ and $e=v_2(j)$ one has $e\le m-2$, so $2^{e+2}\mid q\mid y-x^m_j$ and the condition
$y\in H_e$, which depends only on $y$ modulo $2^{e+2}$, holds for $y$ exactly when it holds for
$x^m_j$. If it holds, subtracting $3(x^m_j-j)+1\equiv0$ from $3(x^m_j-2^e)+1\equiv0$ modulo $2^{e+2}$
gives the source and target congruences
\[
j\equiv2^e,\qquad j+2^{e+1}\equiv3\cdot2^e\pmod{2^{e+2}},
\]
so $j=k2^{e+2}+2^e$ and the target $k2^{e+2}+3\cdot2^e$ stays below $(k+1)2^{e+2}\le q$.

A nonzero entry at $(p,j)$ requires $p=j+d(x^m_j)$ and $c(x^m_j)\ne0$. For $T_{\pm1}$ and $P$ the
displacement is constant; for $Z_\beta$, with $e=v(x^m_j)$, the target congruence gives
$p\equiv3\cdot2^e\pmod{2^{e+2}}$, which determines $e$ (reduce modulo $2^{e+1}$), so $p$ determines
$j$ in all cases. This proves \cref{lem:truncation}.

(a) For $m\ge1$, \cref{lem:truncation} gives $F=G_i-I_m(\tau^m_i)=F\sum_{j\in B}e^m_{jj}$ with
$\card B\le2$, and $\erk{e^m_{jj}}t\le2^{-m}$ by \cref{prop:levels}(b), so $\erk Ft\le2^{1-m}$ for
every $t$. The elements $s(a)$ are exact at every level, and the entry-rank inequalities at
tolerance $\eps/2$ close the set of $d$ satisfying (a) under negation, sums and products; so (a)
holds on the subring generated by the $G_i$ and $s(A)$, which contains $S$.

(b) Approximate every entry $X_{pp'}$ at tolerance $\eps/(ab+1)$ at a common level beyond all
thresholds and use $t(Z)\le\sum_{p,p'}\erk{Z_{pp'}}t$.

(c) The two rings are admissible; apply \cref{prop:levels}(b), (a) and (b).
\end{proof}

\subsection{The extension}\label{sec:ranks-extension}

Let $\mathcal F$ be the free ring on symbols $g_0,g_1,g_2,g_3$ and $\langle a\rangle$, $a\in A$. Let
$\operatorname{ev}\colon\mathcal F\to\mathcal E(A)$ and
$\mathcal T_m\colon\mathcal F\to M_{2^m}(A)$ be the ring homomorphisms with
$\operatorname{ev}(g_i)=G_i$, $\operatorname{ev}\langle a\rangle=s(a)$, $\mathcal T_m(g_i)=\tau^m_i$ and
$\mathcal T_m\langle a\rangle=\diag(a,\dots,a)$, applied entrywise to matrices. The \emph{exceptional set}
$\operatorname{exc}_m(p)$ of $p\in\mathcal F$ is the set of exceptional classes of $\operatorname{ev}(p)$
against $\mathcal T_m(p)$.

\begin{lemma}[relations before extension]\label{lem:relations}
\begin{enumerate}[label=(\alph*)]
\item For every $p\in\mathcal F$ there are $C_p,R_p\in\N$ such that for every $m\ge1$ the set
$\operatorname{exc}_m(p)$ has at most $C_p$ elements and every row of $\mathcal T_m(p)$ has at most
$R_p$ nonzero entries.
\item Let $\Pi,\Pi'\in M_{a,b}(\mathcal F)$ with $\operatorname{ev}(\Pi)=\operatorname{ev}(\Pi')$. There is a real $K$ such
that for every $m\ge1$ and every Sylvester rank $\rho$ on $A$
\[
\bigl|2^{-m}\rho(\flt\mathcal T_m(\Pi))-2^{-m}\rho(\flt\mathcal T_m(\Pi'))\bigr|\le K/2^m .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We induct on $p$. For $-1$ and $\langle a\rangle$ take $C=0$, $R=1$, as
$I_m(\diag(a,\dots,a))=s(a)$; for $g_i$, \cref{lem:truncation} gives $C=2$, $R=1$; for sums take
$C_p+C_{p'}$ and $R_p+R_{p'}$. For a product put $Y=\mathcal T_m(p)$, $Y'=\mathcal T_m(p')$; rows of
$YY'$ have at most $R_pR_{p'}$ nonzero entries. If $j\notin\operatorname{exc}_m(p')$ and no $i$ with
$Y'_{ij}\ne0$ lies in $\operatorname{exc}_m(p)$, the column formula and right linearity give, for
$y\in C^m_j$,
\[
\operatorname{ev}(pp')\delta_y=\sum_i\bigl(\operatorname{ev}(p)\delta_{y+i-j}\bigr)Y'_{ij}
=\sum_i\bigl(I_m(Y)\delta_{y+i-j}\bigr)Y'_{ij}=I_m(YY')\delta_y,
\]
so $\operatorname{exc}_m(pp')$ has at most $C_{p'}+C_pR_{p'}$ elements.

(b) By the column formula, $\mathcal T_m(\Pi_{uw})-\mathcal T_m(\Pi'_{uw})$ vanishes outside the
columns in $\operatorname{exc}_m(\Pi_{uw})\cup\operatorname{exc}_m(\Pi'_{uw})$; the rank calculus gives the
claim with $K=\sum_{u,w}(C_{\Pi_{uw}}+C_{\Pi'_{uw}})$.
\end{proof}

Let $\mathcal U$ be the nonprincipal ultrafilter on $\N$ chosen once for all. Since
$\operatorname{ev}(\mathcal F)$ contains the subring generated by the $G_i$ and $s(A)$, every matrix over an
admissible ring $S$ is $\operatorname{ev}(\Pi)$ for some matrix $\Pi$ over $\mathcal F$.

\begin{theorem}[extension and topology]\label{thm:extension}
Let $S$ be admissible for $\beta$ and $\rho$ a Sylvester rank on $A$. For $X\in M_{a,b}(S)$ and any
$\Pi\in M_{a,b}(\mathcal F)$ with $\operatorname{ev}(\Pi)=X$ the limit
\[
\widehat\rho(X)=\ulim{\mathcal U}\,2^{-m}\rho(\flt\mathcal T_m(\Pi))
\]
exists and does not depend on $\Pi$. The rank function $\widehat\rho$ is a Sylvester rank on $S$ with
$s^*\widehat\rho=\rho$. Two Sylvester ranks on $S$ with the same restriction along $s$ are equal, and
$s\colon A\to S$ is a rank homeomorphism. In particular, if $\beta$ is surjective, $s\colon A\to D_\beta$ is a rank
homeomorphism, and if $A$ is an algebra over a commutative ring $k$ and $\beta$ spans $A$ over $k$, so
is $s\colon A\to D_\beta^k$.
\end{theorem}

\begin{proof}
Write $\rho_m(\Pi)=2^{-m}\rho(\flt\mathcal T_m(\Pi))$, which lies in $[0,a]$ as a rank is at most
the number of rows; the limit along $\mathcal U$ exists by compactness, and by \cref{lem:relations}(b)
it does not depend on $\Pi$, as $K/2^m\to0$ along the nonprincipal $\mathcal U$. Products, direct sums
and block triangular matrices of expressions are expressions for the corresponding matrices over $S$,
and $\mathcal T_m$ and $\flt$ respect them; so each $\rho_m$ satisfies the Sylvester axioms on
expressions, with $\rho_m(\ent1)=2^{-m}\rho(I_{2^m})=1$, and limits along $\mathcal U$ preserve them.
For $X$ over $A$ the expression $(\langle X_{ij}\rangle)_{ij}$ has $\mathcal T_m$-image $X^{(2^m)}$, so
$\rho_m\bigl((\langle X_{ij}\rangle)_{ij}\bigr)=\rho(X)$ for every $m$, and $s^*\widehat\rho=\rho$.

Let $r,r'$ be Sylvester ranks on $S$ with $s^*r=s^*r'$, $X\in M_{a,b}(S)$ and $\eps>0$. By
\cref{prop:density}(a),(b) there are $M$ and $Y\in M_{a,b}(M_{2^M}(A))$ with $t(X-I_M(Y))<\eps/2$ for
every Sylvester rank $t$ on $S$. As $r(I_M(Y))=2^{-M}s^*r(\flt Y)=r'(I_M(Y))$ by
\cref{prop:levels}(b), $\abs{t(X)-t(Z)}\le t(X-Z)$ gives $\abs{r(X)-r'(X)}<\eps$. So $r=r'$.

Restriction is continuous and affine, with inverse $\rho\mapsto\widehat\rho$. With $M,Y$ as above,
\cref{prop:levels}(b) gives $\abs{\widehat\rho(X)-2^{-M}\rho(\flt Y)}<\eps/2$ for every $\rho$, so
$\rho\mapsto\widehat\rho(X)$ is a uniform limit of continuous functions and the inverse is continuous.
The two rings of the last sentence are admissible.
\end{proof}

\section{Matrix realizations of the extension}\label{sec:models}

\begin{lemma}[matrix models]\label{lem:matrix-models}
Let $k$ be a field, $R$ a ring, $\omega$ an ultrafilter on $\N$, $n\colon\N\to\N$ with $n_i>0$
for all $i$, and $\theta_i\colon R\to M_{n_i}(k)$ arbitrary maps.
\begin{enumerate}[label=(\alph*)]
\item For all $a,b\in\N$ and $X\in M_{a,b}(R)$ one has $\rk(\theta_i(X))/n_i\in[0,a]$ for every
$i$, and these numbers converge along $\omega$; write $r_\theta(X)$ for the limit.
\item If $\theta_i(1)-I_{n_i}$ is negligible, then $r_\theta(\ent1)=1$.
\item If $\theta_i(x+y)-\theta_i(x)-\theta_i(y)$ is negligible for all $x,y\in R$, then for all
matrices of compatible sizes
\[
r_\theta(0)=0,\qquad r_\theta(X\oplus Y)=r_\theta(X)+r_\theta(Y),\qquad
r_\theta(X)+r_\theta(Y)\le r_\theta\begin{pmatrix}X&C\\0&Y\end{pmatrix};
\]
if moreover $\theta_i(xy)-\theta_i(x)\theta_i(y)$ is negligible for all $x,y\in R$, then
$r_\theta(XY)\le r_\theta(X)$ and $r_\theta(XY)\le r_\theta(Y)$.
\item Let $R$ be a $k$-algebra. If $R$ is linear sofic over $k$, then $R$ has a faithful Sylvester
rank that is algebra-realizable over $k$. If some rank function on $R$ is faithful and
algebra-realizable over $k$, then $R$ is linear sofic over $k$.
\end{enumerate}
\end{lemma}

\begin{proof}
Ordinary rank is a Sylvester rank: for $F=\left(\begin{smallmatrix}X&C\\0&Y\end{smallmatrix}
\right)$, rank--nullity for $(v_1,v_2)\mapsto v_2$ on $\ker F$ gives $\rk X+\rk Y\le\rk F$. The
expansions under $\theta_i$ of $0$, $\ent1$, $X\oplus Y$, the triangular matrix and $XY$ differ from
the block matrices built from $\theta_i(X),\theta_i(C),\theta_i(Y)$ by finitely many blocks of unit,
additive and multiplicative defects, hence negligibly, and rank is stable under negligible
perturbations; in (a), $[0,a]$ is compact. (d) For linear sofic data $r_\theta$ is a faithful
Sylvester rank realized by the same maps; conversely a realization of a faithful $r$ is linear
sofic data.
\end{proof}

We use the notation of \cref{sec:ranks-extension}, with the evaluation $\operatorname{ev}$, and for
a Sylvester rank $\rho$ of $A$ the extension
$\widehat\rho(X)=\ulim{\mathcal U}2^{-m}\rho(\flt\mathcal T_m(\Pi))$, $\operatorname{ev}(\Pi)=X$,
of \cref{thm:extension}.

\begin{proposition}[paired models]\label{prop:paired-models}
Let $k$ be a field.
\begin{enumerate}[label=(\alph*)]
\item For every ring homomorphism $f\colon A\to D$ and every rank function $r$ on $D$ that is
matrix-realizable over $k$, $f^*r$ is matrix-realizable over $k$. If $f$ is a homomorphism of
$k$-algebras and $r$ is algebra-realizable over $k$, then $f^*r$ is algebra-realizable over $k$.
\item Let $A$ be a ring, $\beta\colon\N\to A$ surjective, $D$ the subring of
$\mathcal E(A)$ generated by $T_1,T_{-1},P,Z_\beta$, and $s\colon A\to D$,
$a\mapsto s(a)$ (\cref{prop:two-generators}). For every Sylvester rank $r$ of $D$, $r$ is
matrix-realizable over $k$ if and only if $s^*r$ is.
\item Let $A$ be a $k$-algebra, $\beta\colon\N\to A$ with $k$-linear span $A$, $D$ the
$k$-subalgebra of $\mathcal E(A)$ generated by $T_1,T_{-1},P,Z_\beta$, and
$s\colon A\to D$, $a\mapsto s(a)$. For every Sylvester rank $r$ of $D$, $r$ is algebra-realizable
over $k$ if and only if $s^*r$ is. Moreover $D$ is linear sofic over $k$ if and only if $A$ is.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) If $\theta_i$ realizes $r$, then $\theta_i\circ f$ realizes $f^*r$: its defects at $x,y$ are
those of $\theta_i$ at $f(x),f(y)$, and it expands $X$ as $\theta_i$ expands $f(X)$.

In (b) and (c) the implications from $r$ to $s^*r$ are (a). Conversely let $\rho=s^*r$ be realized by $\omega,n,\theta_i$. By the uniqueness in
\cref{thm:extension}, $r=\widehat\rho$. As $D$ lies in the ring
generated by $T_{\pm1},P,Z_\beta$ and $s(A)$ (in (c) because $c\cdot1=s(c1_A)$), each $x\in D$ has an
expression $p_x$ with $\operatorname{ev}(p_x)=x$; put $\Theta_{m,i}(x)=\theta_i(\mathcal T_m(p_x))\in M_{2^mn_i}(k)$, with
$\nset{2^m}\times\nset{n_i}$ identified with $\nset{2^mn_i}$. Let $\Omega$ contain
$J\subseteq\N^2$ if and only if $\{m:\{i:(m,i)\in J\}\in\omega\}\in\mathcal U$, and transport it with
the sizes $2^mn_i$ and the maps $\Theta_{m,i}$ to $\N$ by a pairing bijection.

Products. Fix $x,y\in D$ and $m\ge1$, let $Y_1=\mathcal T_m(p_{xy})$, $Y_2=\mathcal T_m(p_x)$, $Y_3=\mathcal T_m(p_y)$ and
$Z=Y_1-Y_2Y_3=\mathcal T_m(p_{xy}-p_xp_y)$. Then
\[
\Theta_{m,i}(xy)-\Theta_{m,i}(x)\Theta_{m,i}(y)=\theta_i(Z)+\Bigl(\theta_i(Y_{1,\alpha\gamma})
-\textstyle\sum_\delta\theta_i(Y_{2,\alpha\delta})\theta_i(Y_{3,\delta\gamma})
-\theta_i(Z_{\alpha\gamma})\Bigr)_{\alpha,\gamma}.
\]
As $\operatorname{ev}(p_{xy})=\operatorname{ev}(p_xp_y)$, the proof of \cref{lem:relations}(b) gives
$\rho(Z)\le K=C_{p_{xy}}+C_{p_xp_y}$ for all $m\ge1$. For fixed $m$ the parenthesized term is
negligible along $\omega$ by finitely many defects of $\theta_i$, so the normalized product defect
has $\omega$-limit at most $2^{-m}K$, which is below any $\eps>0$ for $\mathcal U$-many $m$. Sums
and the unit use $p_{x+y}-p_x-p_y$ and $p_1-1$.

Ranks. For $X\in M_{a,b}(D)$ and $\Pi=(p_{X_{st}})$, reassociating
$\nset a\times(\nset{2^m}\times\nset{n_i})$ turns the expansion of $X$ under $\Theta_{m,i}$ into
that of $\flt\mathcal T_m(\Pi)$ under $\theta_i$. Its rank divided by $2^mn_i$ tends along $\omega$ to
$2^{-m}\rho(\flt\mathcal T_m(\Pi))$, which tends along $\mathcal U$ to $\widehat\rho(X)$. Thus $\Theta$ realizes
$\widehat\rho=r$, proving (b); the same maps serve in (c).

Scalars in (c). For $c\in k$, $p_{cx}$ and $\langle c1_A\rangle p_x$ have the same evaluation and
$\mathcal T_m(\langle c1_A\rangle p_x)=c\,\mathcal T_m(p_x)$, so the product argument applies to
$Z=\mathcal T_m(p_{cx})-c\,\mathcal T_m(p_x)$, the remaining blocks being negligible by additive and
scalar defects of $\theta_i$.

Linear soficity. Linear sofic data of $D$ composed with the injective $s$ are linear sofic data
of $A$. Conversely, for a faithful algebra-realizable Sylvester rank $\rho$ of $A$
(\cref{lem:matrix-models}(d)), $\widehat\rho$, which has $s^*\widehat\rho=\rho$ by \cref{thm:extension}, is faithful by
\cref{prop:ideals-centre}(j) and algebra-realizable by (c), so $D$ is linear sofic by
\cref{lem:matrix-models}(d).
\end{proof}

\section{Growth and adjoining an identity}\label{sec:growth}

The proof of \cref{thm:A} chooses $\beta$ so that growth ascends to the algebra of the four
operators whatever coefficients are inserted later. For a $k$-algebra $A$ and $\beta\colon\N\to A$ let
$U_\beta=\spn_k\{1,T_1,T_{-1},P,Z_\beta\}$; products and powers of subspaces are spans of products.

\subsection{A bound stable under later insertions}\label{sec:growth-cutoff}

Let $\beta_e=0$ for $e\ge m$, let $W\subseteq A$ be a
finitely generated subspace containing $1$ and every $\beta_e$, and let $n,q\in\N$ with $q\ge m+2$
and $2n2^m<2^q$. Then
\begin{equation*}\tag{$\ast$}
\dim_kU_\beta^n\le 2^q\cdot2\cdot(2n2^m+1)\cdot\dim_kW^n.
\end{equation*}
Indeed, put $r=n2^m$. Each of the five spanning operators sends $\delta_x$ to $\delta_{x+d}a$ with
$\abs d\le2^m$ and $a\in W$, with the same $d$ and $a$ at $x$ and $y$ whenever $2^q\mid y-x$ and
$v(x),v(y)$ have equal parity: for $v(x)<m$ the residue modulo $2^{m+2}$ fixes $v$ and the test
for $H_{v(x)}$, and for $v(x)\ge m$ both coefficients vanish. By induction on the length, a word of
length $n$ sends $\delta_x$ to $\delta_{x+d}a$ with $\abs d\le r$ and $a\in W^n$, identically at $x$
and $y$ if $2^q\mid y-x$ and $v(x+d'),v(y+d')$ have equal parity for all $\abs{d'}\le r$. Record
$x$ by its residue modulo $2^q$ and one bit telling whether some $\abs{d'}\le r$ has $v(x+d')\ge q$
even. Two such $d'$ would differ by $d''$ with $2^q\mid3d''$ and $\abs{d''}\le2r<2^q$, so there is
at most one; valuations below $q$ agree at $x+d'$ and $y+d'$ when $2^q\mid y-x$. Hence equal
records give equal parity patterns. Choosing a representative $x_\rho$ of each of the at most
$2^{q+1}$ records, $F\mapsto\bigl((F\delta_{x_\rho})(x_\rho+d)\bigr)_{\rho,\abs d\le r}$ maps
$U_\beta^n$ linearly into $2^{q+1}(2r+1)$ copies of $W^n$, injectively, since every other
coefficient of $F$ equals one of these or lies at $\abs d>r$ and vanishes.

Suppose that $A$ has locally subexponential growth,
$\beta_e=0$ for $e\ge m$, and $\eps>0$. Then there are $q\ge m+2$ and $n>0$ such that
\begin{equation*}\tag{$\ast\ast$}
\dim_kU_{\beta+\gamma}^n\le e^{\eps n}\qquad\text{for every }\gamma\colon\N\to A\text{ with
}\gamma_i=0\text{ for }i<q.
\end{equation*}
Let $W=\spn_k\{\beta_i:i<m\}$ and take $C$ with $\dim_k(k1+W)^j\le Ce^{\eps j/4}$ for all $j$. As $e^{\eps x/4}/x^2\to\infty$, some $t$ has
$48\cdot4^mC\cdot4^t\le e^{\eps2^t/4}$; put $n=2^t$ and $q=t+m+2$. Then $2n2^m=2^{q-1}<2^q$ and
$2n2^m+1\le3n2^m$, so ($\ast$) for $k1+W$ gives $a=\dim_kU_\beta^n$ with
\[
2a\le2\cdot2^q\cdot2\cdot3n2^m\cdot Ce^{\eps n/4}=48\cdot4^mCn^2e^{\eps n/4}\le e^{\eps n/2}.
\]
Fix $\gamma$ and write $Z=Z_\gamma$. We show $ZFZ=0$ for every word $F$ of length $n$ in
$1,T_{\pm1},P,Z_\beta$. If $Z\delta_x\ne0$, then $x\in H_e$ with $e=v(x)\ge q$ and
$Z\delta_x=\delta_y\gamma_e$ for $y=x+2^{e+1}$. By \cref{lem:coefficients}(a), $y\notin H_{v(y)}$.
The column record gives $F\delta_y=\delta_{y+d}\alpha$ with $\abs d\le n2^m<2^q$. If $v(y+d)\ge q$, then $2^q$ divides
$3(y+d)+1-(3y+1)=3d$, so $d=0$ and $Z\delta_y=0$; if $v(y+d)<q$, then $\gamma_{v(y+d)}=0$. Thus
$Z\,U_\beta^n\,Z=0$, and also $Z\,U_\beta^jZ=0$ for $j\le n$ because $1\in U_\beta$. As
$Z_{\beta+\gamma}=Z_\beta+Z_\gamma$, we have $U_{\beta+\gamma}\subseteq U_\beta+kZ$, and induction on
$j\le n$ gives
$U_{\beta+\gamma}^j\subseteq U_\beta^j+U_\beta^j\,Z\,U_\beta^j$: expanding
$(U_\beta+kZ)(U_\beta^j+U_\beta^jZU_\beta^j)$, the term $ZU_\beta^jZU_\beta^j$ vanishes and the
others lie in $U_\beta^{j+1}$ or $U_\beta^{j+1}ZU_\beta^{j+1}$. Spanning sets multiply, so
$\dim_kU_{\beta+\gamma}^n\le a+a^2\le(2a)^2\le e^{\eps n}$.

\subsection{The algebra and ring clauses}

\begin{proof}[Proof of \cref{thm:A}]
(1) Let $A$ be a $k$-algebra spanned by a sequence $(a_i)$; when $A$ is countable take for
$(a_i)$ an enumeration of $A$. Define prefixes $b^{(i)}$ of lengths $m_i$, zero from $m_i$ on:
$b^{(0)}=0$ and $m_0=2$; given $b^{(i)}$, let $q_i\ge m_i$ be the $q$ of ($\ast\ast$)
for $b^{(i)}$ and $\eps=1/(i+1)$ when $A$ has locally subexponential growth, and $q_i=m_i$
otherwise; let $b^{(i+1)}$ agree with $b^{(i)}$ except for the value $a_i$ at $q_i$, and
$m_{i+1}=q_i+1$. The compatible prefixes define $\beta\colon\N\to A$ with $\beta_0=\beta_1=0$ in
which every $a_i$ occurs, so $\beta$ spans $A$, and it is surjective when $A$ is countable. Under
the growth hypothesis $\beta=b^{(i)}+\gamma$ with $\gamma_j=0$ for $j<q_i$, so ($\ast\ast$) gives
$n_i>0$ with $\dim_kU_\beta^{n_i}\le e^{n_i/(i+1)}$; thus for every $\eta>0$ some $l>0$ has
$\dim_kU_\beta^l\le e^{\eta l}$.

Let $D$ be the $k$-subalgebra generated by $T_1,T_{-1},P,Z_\beta$ and $f=s$. If $A$ has
locally subexponential growth, growth ascends: a finitely generated $W\subseteq D$ has
$k1+W\subseteq U_\beta^N$ for some $N>0$, and for $l>0$ with $\dim_kU_\beta^l\le e^{\eps l/N}$
and $p=\lfloor Nn/l\rfloor+1$ the inclusion $U_\beta^{Nn}\subseteq U_\beta^{lp}$ gives
$\dim_k(k1+W)^n\le e^{\eps l/N}e^{\eps n}$. Growth descends in general, as the injective $f$ maps
$(k1+W)^n$ onto $(k1+f(W))^n$ for $W\subseteq A$. As $\beta$ spans and $\beta_0=\beta_1=0$, $D$ contains $s(A)$ and
is generated by two elements as an algebra (\cref{lem:coefficients,prop:two-generators}); for
countable $A$ the ring of the four operators contains $s(A)$, hence the scalars, so it is the ring
underlying $D$, with two ring generators. \Cref{prop:ideals-centre} gives that $D$ is infinite for
$A\ne0$, the centre, the ideal property, simplicity and, by its faithfulness clause, faithfulness in
both directions; restriction is a rank homeomorphism by \cref{thm:extension}, algebra realizability
and linear soficity pass by \cref{prop:paired-models}, and $f$ has the dyadic property by
\cref{prop:density}.

(2) For a countable ring $A$ with an enumeration $g$ put $\beta=(0,0,g_0,g_1,\ldots)$, which is
surjective, and let $D$ be the ring generated by $T_1,T_{-1},P,Z_\beta$; no field enters. The references of (1) give all assertions, with matrix realizability over
every field $k$ by \cref{prop:paired-models}.

(3) If a single element $g$ generates $D$ as a $k$-algebra, every element of $D$ is a polynomial in
$g$, so $D$ is commutative. For a $k$-algebra homomorphism $\varphi\colon M_2(k)\to D$ this gives
$\varphi(E_{00})=\varphi(E_{01})\varphi(E_{10})=\varphi(E_{10})\varphi(E_{01})=\varphi(E_{11})$,
while $E_{00}\ne E_{11}$; so $\varphi$ is not injective.
\end{proof}

\subsection{Adjoining an identity}

For a nonunital $A$ as in \cref{thm:C} let $A^+=k\oplus A$ with
$(c,x)(d,y)=(cd,\,cy+dx+xy)$, a unital $k$-algebra containing $A$ as $x\mapsto(0,x)$.

\begin{proof}[Proof of \cref{thm:C}]
If $(a_i)$ spans $A$, then $1,(0,a_0),(0,a_1),\ldots$ span $A^+$. Clause (1) of \cref{thm:A}
gives $f\colon A^+\to D$, and $x\mapsto f(0,x)$ is injective, multiplicative and $k$-linear. As
$A^+\ne0$, $D$ is infinite and generated by two elements as an algebra. If $k$ is countable, so is
$A^+$, and $D$ is generated by two elements as a ring. By \cref{thm:A} it remains to compare $A^+$ with $A$ for linear soficity and
growth.

Linear soficity. Models of $A^+$ restricted along $x\mapsto(0,x)$ keep their defects and their
non-negligibility at $x\ne0$. Conversely, for a nonunital model $\theta_i$ of $A$ of sizes $n_i$ put
$\Theta_i(c,x)=\bigl(\theta_i(x)+cI_{n_i}\bigr)\oplus cI_{n_i}\in M_{2n_i}(k)$. The second block
has no defects, and each defect of the first is a finite sum of defects of $\theta$; the unit
defect $\theta_i(0)$ is the additive defect at $(0,0)$. The normalized rank of $\Theta_i(c,x)$ is the mean of those of its
blocks. If it tends to $0$, so does the rank of $cI_{n_i}$, which is $1$ for $c\ne0$; hence $c=0$,
then $\theta_i(x)$ is negligible and $x=0$.

Growth. With the nonunital powers $W_n$ of \cref{def:generation}, induction gives
$(0,W_n)\subseteq(k1+(0,W))^n$ for finitely generated $W\subseteq A$, and
$(k1+U)^n\subseteq k\oplus W_n$ for finitely generated $U\subseteq A^+$ and the projection $W$ of
$k1+U$ to $A$; so each of the growths of $A$ and $A^+$ bounds the other.

The sentence of \cref{thm:C} beginning with ``Moreover'' follows from the two-generation and linear soficity clauses
of \cref{thm:A}(1) and of the assertions just proved. For the last sentence, if $n_i=0$ for
$\omega$-almost all $i$, the quotient is $0$, so $A'=0$, which is two-generated and quotient sofic,
respectively $A=0$, which is linear sofic. Otherwise representatives $\theta_i(x)$ of the image of
$x$, replaced by $0\in M_1(k)$ where $n_i=0$, have negligible defects and are not negligible for
$x\ne0$, so $A'$, respectively $A$, is linear sofic in the sense of \cref{def:realizations}, without
the unit condition for $A$. The sentence beginning with ``Moreover'' gives a two-generated linear sofic $D$. For a
model $\theta_i$ of $D$ along $\omega'$ of sizes $n'_i$ the maps $x\mapsto\theta_i(x)\otimes I_{i+1}$
form a model with the same normalized ranks and sizes $(i+1)n'_i\to\infty$, and taking classes gives
an injective $k$-algebra homomorphism $D\to\prod_iM_{(i+1)n'_i}(k)/\Neg_{\omega'}$.
\end{proof}

\section{A prescribed rank on two simple rings}\label{sec:regular}

Let $k$ be a field, $\omega$ an ultrafilter on $\N$ and $n\colon\N\to\N$ with all $n_i>0$. Since rank
is subadditive and $\rk(YZ),\rk(ZY)\le\rk Z$, the negligible sequences form a two-sided ideal $\Neg_\omega$ of
$\prod_iM_{n_i}(k)$; put $\Ult(k,n,\omega)=\prod_iM_{n_i}(k)/\Neg_\omega$, a $k$-algebra with
projection $\pi$. Fix a representative $\rho(x)=(\rho_i(x))_i$ of every $x\in\Ult$ and let
$\rU=r_\rho$ be the limit of \cref{lem:matrix-models}(a).

\begin{proposition}\label{prop:ultraproduct}
Let $k$, $\omega$ and $n$ be as above.
\begin{enumerate}[label=(\alph*)]
\item $\Ult(k,n,\omega)$ is von Neumann regular.
\item $\rU$ is a faithful Sylvester rank on $\Ult(k,n,\omega)$ with strict comparison, and it is
algebra-realizable over $k$.
\item Let $r$ be a faithful rank function on a ring $A$ that is matrix-realizable over $k$. Then
there are an ultrafilter $\omega$ on $\N$, sizes $n_i>0$ and an injective ring homomorphism
$f\colon A\to\Ult(k,n,\omega)$ with $f^*\rU=r$. If $A$ is a $k$-algebra and $r$ is
algebra-realizable over $k$, then $f$ can be taken to be a homomorphism of $k$-algebras.
\end{enumerate}
\end{proposition}

\begin{proof}
Over $k$ a linear map $\phi$ has the inner inverse $s_0p_0$, where $p_0$ is a left inverse of the
inclusion of $\im\phi$ and $s_0$ a section of $\phi$ onto $\im\phi$. If $\dim\im\phi<\dim\im\psi$, write
$\phi\colon V\to W$, $\psi\colon V'\to W'$. Choose an injection $u\colon\im\phi\to\im\psi$, a
section $s\colon\im\psi\to V'$ and a map $p\colon W'\to\im\phi$ with
$p\,\mathrm{incl}_{\im\psi}u=1$. Then $Q=su\phi$ and $P=\mathrm{incl}_{\im\phi}p$ give
$P\psi Q=\phi$. (a) Apply the first fact to each $\rho_i(x)$ and project. (b) The defects of $\rho$
project to $0$, hence are negligible, so $\rU$ is a Sylvester rank by \cref{lem:matrix-models},
algebra-realized by $\rho$ itself; if $\rU(\ent x)=0$, then $\rho(x)$ is negligible and $x=0$. If
$\rU(X)<\rU(Y)$, then $\rk\rho_i(X)<\rk\rho_i(Y)$ for $\omega$-almost all $i$; factor there
$\rho_i(X)=P_i\rho_i(Y)Q_i$ by the second fact, put $P_i=Q_i=0$ elsewhere, and project blockwise,
which is multiplicative, to get $X=PYQ$ over $\Ult$. (c) For a
realization $\theta$ of $r$, $f(x)=\pi(\theta(x))$ is a ring homomorphism, and $f^*\rU=r$ because
$\rho(f(x))-\theta(x)$ is negligible. If $f(x)=f(y)$, then $r(\ent{x-y})=\rU(0)=0$ and $x=y$. In the algebra case the scalar
defect at $1$ gives $f(c1)=c1$.
\end{proof}

A rank function realized by maps $\theta_i$ is, by the argument of (c), the pullback of $\rU$ along
$x\mapsto\pi(\theta(x))$, so it satisfies the Sylvester axioms by (b); faithfulness is not needed.

\begin{lemma}\label{lem:countable-closure}
Let $R$ be a ring and $r$ a rank function on $R$; for a subring $B$ write $r|_B$ for its pullback.
\begin{enumerate}[label=(\alph*)]
\item If $R$ is von Neumann regular and $r$ has strict comparison, every countable $S\subseteq R$
lies in a countable von Neumann regular subring $B$ such that $r|_B$ has strict comparison and
$\centre B\subseteq\centre R$.
\item If $r$ is a Sylvester rank with strict comparison, then $r$ is unique; if moreover $r$ is
faithful, then $R$ is simple.
\item If $R$ is von Neumann regular and $r$ is a faithful Sylvester rank with strict comparison,
then for every ring homomorphism $f\colon A\to R$ from a countable ring $A$ there is a countable
von Neumann regular simple subring $B\supseteq f(A)$ of $R$ such that $r|_B$ is unique, faithful and
has strict comparison, and $\centre B\subseteq\centre R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Choose $g(x)$ with $xg(x)x=x$, $z(x)$ with $z(x)x\ne xz(x)$ for $x\notin\centre R$, and
$P,Q$ with $PYQ=X$ whenever $r(X)<r(Y)$. Let $B_0$ be the subring generated by $S$, $B_{m+1}$ the
subring generated by $B_m$ and the elements chosen for entries and matrices over $B_m$, and
$B=\bigcup_mB_m$, a countable subring. A finite matrix over $B$ lies over some $B_m$, so $B$ is
regular, $r|_B$ has strict comparison, and $x\in\centre B$ commutes with $z(x)\in B$, hence lies in
$\centre R$.

(b) A Sylvester rank $t$ on $R$ has $t(X)\le t(Y)$ whenever $r(X)<r(Y)$, as then $X=PYQ$. If
$r(X)\ne t(X)$, with values $x<y$, take integers $m>0$ and $n$ with $mx<n<my$; the matrix $D_m$
replacing each entry of $X$ by its scalar $m\times m$ diagonal matrix has $r(D_m)=m\,r(X)$ and
$t(D_m)=m\,t(X)$, and comparing $D_m$ with $I_n$ under $r$ and transferring to $t$ contradicts
$mx<n<my$.

Let $r$ be faithful. If $0=1$, then $1=r(\ent1)=r(0)=0$; so $R\ne0$. If a two-sided ideal $I$
contains $x\ne0$, then $\erk xr>0$; for $m>1/\erk xr$ the diagonal $D\in M_m(R)$ with entries $x$
has $r(D)=m\erk xr>r(\ent1)$, so $\ent1=PDQ$ and $1=\sum_{p,q}P_{0p}D_{pq}Q_{q0}\in I$.

(c) Apply (a) to $f(A)$; $r|_B$ is a faithful Sylvester rank, and (b) applies to $B$.
\end{proof}

\begin{theorem}\label{thm:D}
Let $k$ be a field, $A$ a countable ring and $r$ a faithful rank function on $A$ that is
matrix-realizable over $k$. There are rings $B$ and $D$ in the universe of $k$, injective homomorphisms $i\colon A\to B$
and $j\colon B\to D$ and a rank function $t$ on $D$ with the following properties. $B$ is countable,
von Neumann regular and simple; $j^*t$ is the unique Sylvester rank on $B$, has strict comparison,
and is faithful and matrix-realizable over $k$; $j$ preserves the centre and has the dyadic
property. $D$ is countable, infinite, simple and generated by two elements; $t$ is the unique
Sylvester rank on $D$ and is faithful and matrix-realizable over $k$; and $(j\circ i)^*t=r$. The
same holds when $A$ is a $k$-algebra, countable as a set, and $r$ is algebra-realizable over $k$,
with $B$ and $D$ $k$-algebras, $i$ and $j$ $k$-algebra homomorphisms and algebra-realizable in
place of matrix-realizable.
\end{theorem}

\begin{proof}[Proof of \cref{thm:D}]
By \cref{prop:ultraproduct}(c) and \cref{lem:countable-closure}(c) there are an injective
$f\colon A\to\Ult$ with $f^*\rU=r$ and a countable regular simple $B\supseteq f(A)$ on which
$\rU|_B$ is unique, faithful, with strict comparison, and realized by $\rho$; let $i$ be $f$ with
codomain $B$. The ring clause of \cref{thm:A} for $B$ gives $j\colon B\to D$ whose restriction of
rank spaces is bijective, so $D$ has exactly one Sylvester rank $t$, $j^*t=\rU|_B$ and $(ji)^*t=r$;
the other properties come from \cref{thm:A}, and countability from the two generators. For algebras
$B\ni c1$ is a subalgebra, of countable dimension as a countable set, and the algebra clause
replaces the ring clause.
\end{proof}

\begin{corollary}\label{cor:restriction}
Let $\mathcal C$ be a class of rings and $A$ a countable simple ring such that every additive and
multiplicative map from $A$ to a member of $\mathcal C$ is zero.
\begin{enumerate}[label=(\alph*)]
\item There is an injective ring homomorphism $f\colon A\to D$ into a countable, infinite, simple
ring $D$ generated by two elements such that every additive and multiplicative map from $D$ to a
member of $\mathcal C$ is zero, and for every unique faithful rank function $r$ on $A$ some unique
faithful rank function $t$ on $D$ has $f^*t=r$.
\item If $A$ is an algebra over a field $k$, there is an injective homomorphism of $k$-algebras
$f\colon A\to D$ into an infinite simple $k$-algebra $D$, generated by two elements as a $k$-algebra
and as a ring, such that every additive and multiplicative map from $D$ to a member of
$\mathcal C$ is zero.
\end{enumerate}
\end{corollary}

\begin{proof}
Take $f$ from the ring, respectively algebra, clause of \cref{thm:A}, the countable $A$ having
countable dimension; $D$ is countable by its two
generators. An additive and multiplicative $\psi\colon D\to T\in\mathcal C$ has
$\psi(1)=\psi(f(1))=0$, so $\psi(x)=\psi(x)\psi(1)=0$. A unique $r$ is the image of exactly one
Sylvester rank $t$ under the rank homeomorphism; $t$ is unique, and faithful by \cref{thm:A}.
\end{proof}

Ryan \cite[Theorem~6.4, pp.~29--30]{ryan2026regular} constructs a countable simple von Neumann
regular $\Q$-algebra with a faithful rank function on elements, unique among such functions, that
admits no nonzero ring homomorphism, unital or not, into a matrix rank ultraproduct over fields of
characteristic zero.

\section{Common models and a fixed commutator}\label{sec:units}

In a group $[a,b]=aba^{-1}b^{-1}$, a simple group is nontrivial, and $\units D$ is the group of units of a
ring $D$.

\begin{definition}[finite tests]\label{def:tests}
Let $G$ be a group, $k$ a field, $F\subseteq G$ finite and $\eps>0$ real.
\begin{enumerate}[label=(\alph*)]
\item $G$ is \emph{linear sofic over $k$} if there is $c\colon G\to\R$ with $c(g)>0$ for $g\ne1$
such that for all $F,\eps$ there are $n>0$ and $\theta\colon G\to\GL_n(k)$ with $\theta(1)=1$,
$\rk(\theta(gh)-\theta(g)\theta(h))\le\eps n$ for $g,h\in F$ and $\rk(\theta(g)-I)\ge c(g)n$ for
$g\in F\setminus\{1\}$.
\item $G$ is \emph{sofic} if for all $F,\eps$ there are $m>0$ and $\sigma\colon G\to\Sym(\nset m)$
with $\sigma(1)=1$, at most $\eps m$ points $x$ with $\sigma(gh)x\ne\sigma(g)\sigma(h)x$ for
$g,h\in F$, and at most $\eps m$ fixed points of $\sigma(g)$ for $g\in F\setminus\{1\}$.
\item $G$ is \emph{hyperlinear} if for all $F,\eps$ there are $n>0$ and $U\colon G\to\Uni(n)$ with
$U(1)=1$, $\sum_{i,j}\abs{(U(gh)-U(g)U(h))_{ij}}^2\le\eps n$ for $g,h\in F$ and
$\abs{\Tr U(g)}\le\eps n$ for $g\in F\setminus\{1\}$, where $\Uni(n)$ is the unitary group of
$M_n(\C)$.
\end{enumerate}
\end{definition}

\begin{definition}[rank metrics, property (T) and elementary groups]\label{def:groups}
Let $G$ be a group and $k$ a field.
\begin{enumerate}[label=(\alph*)]
\item A function $d\colon G\times G\to\R$ is a \emph{rank metric over $k$} if $d(g,h)>0$ for
$g\ne h$ and there are an ultrafilter $\omega$ on $\N$, sizes $n_i>0$ and maps
$\theta_i\colon G\to\GL_{n_i}(k)$ with $\theta_i(1)=1$ for every $i$ such that for all $g,h\in G$
\[
\ulim{\omega}\rk(\theta_i(gh)-\theta_i(g)\theta_i(h))/n_i=0,\qquad
\ulim{\omega}\rk(\theta_i(g)-\theta_i(h))/n_i=d(g,h).
\]
\item $G$ has \emph{property~(T)} if there are a finite $Q\subseteq G$ and a real $\kappa>0$ such
that for every complex Hilbert space $\mathcal H$ of type $\Type0$, every homomorphism $\pi$ from
$G$ to the group of linear isometric bijections of $\mathcal H$ and every unit vector $\xi$ with
$\nrm{\pi(q)\xi-\xi}<\kappa$ for all $q\in Q$ there is $\eta\ne0$ with $\pi(g)\eta=\eta$ for all
$g\in G$; such $(Q,\kappa)$ is a \emph{Kazhdan pair} of $G$.
\item For a ring $R$, $n\in\N$ and $i\ne j$ in $\nset n$ let $x_{ij}(a)=I+E_{ij}(a)$, where
$E_{ij}(a)\in M_n(R)$ has entry $a$ at $(i,j)$ and zero elsewhere. The \emph{elementary group}
$\EL_n(R)$ is the subgroup of $\GL_n(R)$ generated by all $x_{ij}(a)$, and
$\Pj D=\EL_5(D)/\centre{\EL_5(D)}$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:units}
Let $k$ be a field and $G$ a group.
\begin{enumerate}[label=(\alph*)]
\item If $d$ is a rank metric over $k$ on $G$, there are an ultrafilter $\omega$ on $\N$, sizes
$n_i>0$ and an injective homomorphism $f\colon G\to\units{\Ult(k,n,\omega)}$ with
$\erk{f(g)-f(h)}{\rU}=d(g,h)$ for all $g,h\in G$.
\item If $n_i>0$ for all $i$ and $f\colon G\to\units{\Ult(k,n,\omega)}$ is an injective
homomorphism, then $(g,h)\mapsto\erk{f(g)-f(h)}{\rU}$ is a rank metric over $k$ on $G$.
\item If $G$ carries a rank metric over $k$, then $G$ is linear sofic over $k$.
\end{enumerate}
\end{lemma}

\begin{proof}
For the class $x$ of $(X_i)$, $\erk x{\rU}=\ulim\omega\rk(X_i)/n_i$, since $(X_i-\rho_i(x))$ is
negligible. (a) The classes of the model matrices $\theta_i(g)$ form a homomorphism into the units,
since the defects are negligible and $\theta_i(1)=1$; the distances are the limits above, and $d>0$
off the diagonal gives injectivity. (b) Units of $\Ult$ lift to invertible matrices: if $X_i,Y_i$
lift $f(g),f(g)^{-1}$ and $PX_iQ=\diag(I_r,0)$ is a rank normal form, then $U_i=P^{-1}Q^{-1}$ has
$\rk(X_i-U_i)=n_i-r\le\rk(X_iY_i-I)$, as $n_i\le\rk(X_iY_i)+\rk(X_iY_i-I)$ and
$\rk(X_iY_i)\le r$; this is negligible. These lifts,
with identities lifting $1$, model $f$, and positivity off the diagonal follows from faithfulness of
$\rU$ and injectivity. (c) Take $c(g)=d(g,1)/2$ and one index in the $\omega$-large set where the
finitely many tests hold.
\end{proof}

\begin{lemma}\label{lem:separation}
Let $k$ be a field and $G$ a group that is linear sofic over $k$.
\begin{enumerate}[label=(\alph*)]
\item For every finite $F\subseteq G$ and every real $\eps>0$ there are $n>0$ and
$\theta\colon G\to\GL_n(k)$ with $\theta(1)=1$,
$\rk(\theta(gh)-\theta(g)\theta(h))\le\eps n$ for $g,h\in F$ and
$\rk(\theta(g)-I)\ge(1/3-\eps)n$ for $g\in F\setminus\{1\}$.
\item If $G$ is countable, there is a rank metric $d$ over $k$ on $G$ with $d(g,1)\ge1/3$ for all
$g\ne1$.
\end{enumerate}
\end{lemma}

\begin{proof}
For square matrices $Q,B$ of sizes $x$ and $N>0$ with $\rho=\rk(Q-I)$ and $\beta=\rk(B-I)$, the range of
$Q\otimes B-I$ contains the independent subspaces $\im(Q-I)\otimes\ker(B-I)$ and
$(C\cap\ker(Q-I))\otimes\im(B-I)$, $C$ a complement of $\im(Q-I)$, so
$\rk(Q\otimes B-I)\ge\rho(N-3\beta)+x\beta$. For $3\beta\le N$ and $\lambda=1-3\beta/N$, induction
over tensor powers gives $\rk(B^{\otimes l}-I)\ge\frac13(1-\lambda^l)N^l$, and
$\rk(Y^{\otimes l}-Y'^{\otimes l})\le lN^{l-1}\rk(Y-Y')$ for $Y,Y'$ of size $N$. (a) Let $0<a\le1$ with $a\le c(g)$ on
$F\setminus\{1\}$ and $(1-a)^l<\eps$, $l\ge1$; for a model $\theta_0$ of size $n_0$ with tolerance
$\eps/(l+1)$, $\theta(g)=(\theta_0(g)\oplus I\oplus I)^{\otimes l}$ has $N=3n_0$,
$\lambda\le1-a$ off the identity, separation at least $\frac13-\eps$ and normalized defect at most
$\eps$. (b) The models of (a) for the first $i$ elements of an enumeration, with tolerance $2^{-i}$,
define $d$ along a free ultrafilter, and $d(g,h)=0$ forces $g=h$ by faithfulness of $\rU$.
\end{proof}

SauersML states that over every field a linear sofic group, with separating numbers that may
depend on the element, has approximations fixing the identity with rank distance at least
$1/2-\eps$ from $1$ on each finite set of nonidentity elements \cite[Claim, item~2,
lines~20--21]{sauersml2026half}, and that a countable such group has approximations in which every $g$ of a finite set has rank
distance within $\eps$ of $1-1/\operatorname{ord}(g)$ \cite[Theorem,
lines~13--15]{sauersml2026cyclic}.

\begin{proposition}\label{prop:one-group}
Let $k$ be a field and, for $j\in\N$, let $G_j$ be a countable group with a rank metric $d_j$ over
$k$. There are a countable group $L$, in the universe of $k$, a rank metric $r$ over $k$ on $L$ and
injective homomorphisms $\iota_j\colon G_j\to L$ with $r(\iota_jx,\iota_jy)=d_j(x,y)$ for all $j$
and $x,y\in G_j$.
\end{proposition}

\begin{proof}
Fix a free ultrafilter $\mathcal H$. If $(\omega,n,\theta)$ models $d_j$, the arrays of normalized
defects and differences of $\theta_i$, indexed by $G_j^2$ in a fixed enumeration, tend along
$\omega$ to $(0,d_j(g,h))_{(g,h)}$. Choose, for each $i$, an index $\sigma(i)$ at which the first
$i$ coordinates of both arrays are within $1/(i+1)$ of their limits. Using $\theta_{\sigma(i)}$ for $i\ge j$ and
the trivial model of size $1$ for $i<j$ gives models of $d_j$ along $\mathcal H$ with sizes
$m_{j,i}$, and $m_{j,i}\mid N_i=\prod_{j\le i}m_{j,i}$. The unital homomorphisms
$D_q(X)=X\oplus\dots\oplus X$, with $\rk D_qX=q\rk X$, amplify each of these to a model of size
$N_i$ with the same normalized ranks, which by \cref{lem:units}(a) gives an injective
$G_j\to\units{\Ult(k,N,\mathcal H)}$ with distances $d_j$. The subgroup
$L$ generated by the images is countable, as an image of a free group on a countable set, and
\cref{lem:units}(b) gives its metric $r(x,y)=\erk{x-y}{\rU}$.
\end{proof}

\begin{lemma}\label{lem:facts}
Let $k$ be a field.
\begin{enumerate}[label=(\alph*)]
\item If $h\colon H\to G$ is an injective homomorphism of groups and $G$ is sofic, then $H$ is sofic;
if $G$ is linear sofic over $k$, then $H$ is linear sofic over $k$.
\item There is a countable group $H$ in $\Type0$ that is linear sofic over $k$ and not sofic.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Pull models for $h(F)$ and the separating function back along $h$. (b) For the dyadic semidirect product $\Vdy$ of Li \cite[Theorem~1.1]{li2026dyadic}, called $V$ in
B0062 \cite{clarelab2026b0062} and distinct from Thompson's group $V$, the group $H=\EL_4(\Z[\Vdy])$
if $\operatorname{char}k=0$, and $H=\EL_4(\F_p[\Vdy])$ if $\operatorname{char}k=p>0$, is countable,
nonsofic and linear sofic over $k$ by Li's Theorem~1.1(a) and (b) as proved in Lean in B0062,
through Burton's criterion \cite{burton2026hns}, results of OpenAI \cite{openai2026tenproofs} and the
work of the group-approximation authors \cite{groupapproximation2026free,groupapproximation2026ga}.
\end{proof}

Joining two rank-metric models along an ultrafilter on pairs of indices that pushes to both given
ultrafilters, and amplifying to the product sizes, embeds both groups isometrically in one unit
group $\units{\Ult(k,N,\mu)}$; applied to $H$ with the metric of \cref{lem:separation}(b) and to
$L$ of \cref{prop:one-group}, this allows $L$, with the same isometric $\iota_j$, to be chosen
containing $H$ and hence, by \cref{lem:facts}(a), not sofic.

\begin{lemma}\label{lem:exceptional-block}
Let $k$ be a field and $d$ a rank metric over $k$ on a group $G$. There are an ultrafilter $\omega$
on $\N$, sizes $n_i>0$, an injective homomorphism $f\colon G\to\units{\Ult(k,n,\omega)}$ with
$\erk{f(g)-f(h)}{\rU}=d(g,h)$ for all $g,h\in G$, and $b\in\units{\Ult(k,n,\omega)}$ such that for
every $g\in G$ there is $a\in\units{\Ult(k,n,\omega)}$ with $aba^{-1}b^{-1}=f(g)$.
\end{lemma}

\begin{proof}
One block. Let $q,n\ge1$, let $e$ be the permutation of $\nset q$ with $e(j)=j-1$ for $j\ne0$
and $e(0)=q-1$, and let $b_q\in\GL_{nq}(k)$ permute blocks of size $n$ so that it conjugates
$\diag(A_0,\dots,A_{q-1})$ to $\diag(A_{e(0)},\dots,A_{e(q-1)})$. For $u\in\GL_n(k)$ and
$a=\diag(1,u,\dots,u^{q-1})$,
\[
ab_qa^{-1}b_q^{-1}=a\cdot\bigl(b_qa^{-1}b_q^{-1}\bigr)=\diag\bigl(u^j(u^{e(j)})^{-1}\bigr)_{j<q},
\]
whose block $j\ne0$ is $u^ju^{-(j-1)}=u$, so $D_q(u)-ab_qa^{-1}b_q^{-1}$ has rank at most $n$.

Repetition. Let $(\omega,n,\theta)$ model $d$, fix a free ultrafilter $\mathcal U$ and let $\Omega$
be the ultrafilter on $\N$ built from $\omega$ and $\mathcal U$ through a pairing bijection
$\langle m,i\rangle$ as in the proof of \cref{prop:paired-models}, with sizes
$N_{\langle m,i\rangle}=2^mn_i$. The matrices $M_g(\langle m,i\rangle)=D_{2^m}(\theta_i(g))$ have
at $\langle m,i\rangle$ the normalized defects and differences of $\theta$ at $i$, so as in
\cref{lem:units}(a) their classes give an injective $f\colon G\to\units{\Ult(k,N,\Omega)}$ with
distances $d$.

The commutator. Let $b$ be the class of $(b_{2^m})$, with blocks of size $n_i$ at
$\langle m,i\rangle$, and $a$ the class of the matrices $a$ above for $u=\theta_i(g)$. Classes
multiply termwise, and $\rk(M_g-[a,b])\le n_i$ at $\langle m,i\rangle$, which is $2^{-m}$ after
normalization, so the difference is negligible along $\Omega$
and $aba^{-1}b^{-1}=f(g)$, with $b$ independent of $g$.
\end{proof}

Bartholdi and Erschler \cite[\S2(i), p.~607]{bartholdi2014imbeddings} place a countable group in a
wreath product with the integers so that each of its elements is a commutator with the fixed shift,
crediting the construction to Neumann and Neumann; no rank is controlled there.

\section{The half subgroup of Thompson's group and the obstruction}\label{sec:half}

\begin{definition}\label{def:thompson}
For a finite binary word $p$ and $x\in\{0,1\}^\N$ let $px$ be their concatenation. A permutation
$\sigma$ of $\{0,1\}^\N$ is a \emph{prefix replacement} if there are finitely many pairs
$(p_l,q_l)$ of finite words such that every $x$ equals $p_ly$ for some $l$ and $y$, and
$\sigma(p_ly)=q_ly$ for all $l$ and $y$. \emph{Thompson's group} $V$ is the group generated by the
prefix replacements, and $V_0\le V$ is the subgroup of elements fixing every sequence that begins
with $1$, so that $V_0$ acts on the sequences beginning with $0$. For a commutative ring $K$ let
$P=\EL_3(K[V])$ and let $H\le P$ be generated by the $x_{ij}(a)$, $i\ne j$, with $a$ in the image
of $K[V_0]\to K[V]$. For a subgroup $H$ of a group $P$, a \emph{compressor} of $H$ is a $t\in P$ with
$tHt^{-1}\subseteq H$, and $H$ is \emph{infranormal} in $P$ if its compressors generate $P$.
\end{definition}

\begin{theorem}\label{thm:E}
The group $V$ is finitely generated and sofic. Fix universes $v,w$, let $K$ be a nonzero
commutative ring in $\Type0$ and $P$, $H$ as in \cref{def:thompson}.
\begin{enumerate}[label=(\arabic*)]
\item $H$ is infranormal in $P$, its centralizer $\Cent_P(H)$ is infinite and not normal in $P$,
and $P$ is not hyperlinear.
\item There is $b\in P$, $b\ne1$, such that $f(b)=1$ for every field $k$ in $\Type v$, every
finite-dimensional $k$-algebra $R$ in $\Type w$ and every homomorphism $f\colon P\to\units R$.
\item If $K$ is finitely generated as a ring, then $P$ is countable, and $P$ and $H$ are finitely
generated and have property~(T).
\item For every field $k$ in $\Type v$ and every injective homomorphism $K\to k$, $P$ is linear
sofic over $k$.
\end{enumerate}
\end{theorem}

Clause~(4) has no content when $K$ admits no injective homomorphism into a field.

For incomparable finite binary words $a,b$ (neither is a prefix of the other) let $(a,b)$ be the
permutation of $\{0,1\}^\N$ that exchanges $ax$ and $bx$ for every sequence $x$ and fixes every
other sequence. For a permutation $g$ of $\{0,1\}^\N$ and a word $p$ let $g_p$ be the permutation
$px\mapsto p\,g(x)$, fixing the sequences that do not begin with $p$; thus $g\mapsto g_p$ is an
injective homomorphism. Put $X=(0,1)$, $X_0=(00,01)$, $X_1=(10,11)$ and $\rho=X_1\,X\,(00,1)$, the
prefix replacement with table $00,01,1\mapsto 0,10,11$.

\begin{lemma}\label{lem:prefix-generators}
\begin{enumerate}[label=(\alph*)]
\item The prefix replacements form a subgroup of the permutation group of $\{0,1\}^\N$. Hence $V$ is
the set of prefix replacements, and $V$ is countable.
\item Every subgroup of the permutation group of $\{0,1\}^\N$ that contains $(a,b)$ for all
incomparable words $a,b$ contains every prefix replacement.
\item $V$ is generated by the elements $g_p$ with $p$ the empty word, $0$ or $1$ and $g$ one of
\[
(0,1),\quad(00,1),\quad(10,11),\quad(0,10),\quad(00,10),
\]
where $g_p=g$ for the empty word. In particular $V$ is finitely generated, and $V$ is generated by the
swaps $(a,b)$ of incomparable words.
\item For incomparable words $a,b$ one has $(a,b)=[(a0,b0),\,(a0,a1)(b0,b1)]$, and both arguments
lie in $V$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Refining rules, $\sigma$ is a prefix replacement if and only if for some $L$ each word $c$ of
length $L$ has $c'$ with $\sigma(cx)=c'x$; this passes to products and inverses, and tables are finite
lists. (b) A table carries the code of all words of length $L$ onto a complete prefix code of the
same size. For complete prefix codes of equal size, induction on the size (merge a deepest sibling pair in
each code, match the shorter codes, adjust by a swap of leaves, expand) gives an element of the
subgroup carrying each word of the first onto one of the second; a remaining permutation of a code
is a product of leaf transpositions. (c) Let $Q$ be generated by the
fifteen elements. Conjugation by $\rho^{\pm1}$ and $X$ carries the copies at $0$ and $1$ to those at
$00,11,10,01$, so $Q$ is closed under $g\mapsto g_p$ for every word $p$. For every nonempty word $a$
some $h\in Q$ has $h(0x)=ax$, by induction from $1$, $X$, $h_0\rho^{-1}$ and $h_1(0,10)$; conjugating
$(0,1),(00,1),(0,10),(00,10)$ by such elements at $0$ and $1$ gives every $(0a,1b)$, prefixing gives
every swap, and (b) shows $Q=V$. (d) The second argument conjugates $(a0,b0)$ to $(a1,b1)$; test
the cylinders $a0,a1,b0,b1$.
\end{proof}

\subsection{Finite models of the binary action}\label{sec:half-sofic}
The construction of this step, through the
rigid stabilizer of $11C$, the encoding $w\mapsto w10^\infty$ and rooted labelled binary graphs, is
that of Chaudkhari, Juschenko and Muliarchyk \cite[Theorem~6.1, pp.~21--24]{chaudkhari2026thompson},
who take two generators of $V$ from Bleak and Quick \cite[Theorem~1.3, p.~1408]{bleak2017infinite}.
The stabilizer $W\le V$ of $0^\infty$ and $10^\infty$ contains the copy $\{g_{11}:g\in V\}$ of $V$
and acts faithfully on finite words through $w\mapsto w10^\infty$, each $g$ with a bound
$k_g$, also valid for $g^{-1}$, such that $g$ fixes the empty word, $\abs{gw}\le\abs w+k_g$ and
$g(wu)=(gw)u$ for $\abs w\ge k_g$. For $N\ge1$ a binary graph $z$ on $\nset N$ gives each vertex two
successors, $w_z$ ends the walk of $w$ from the root $0$, and of the $N^{2N}$ graphs, uniformly
weighted, at most the proportion $4^{r+1}/N$ is not injective to depth $r$ (distinct words of length
at most $r$ ending at distinct vertices). Relabelling $z$ by a word permutation $\tau$ of bound $K$
makes $(\tau(yb))_z$ the $b$-successor of $(\tau y)_z$, $\abs y<K$; for $z$ injective to depth
$r\ge2K$ the result $R_\tau z$ has $w_{R_\tau z}=(\tau w)_z$ for $\abs w+K\le r$, so is injective to
depth $r-K$, $R_{\tau_1}R_{\tau_2}=R_{\tau_2\tau_1}$ at depth $6K$ when $\tau_1,\tau_2,\tau_2\tau_1,
(\tau_2\tau_1)^{-1}$ have bound $K$, and $R_\tau$ is injective on the graphs injective to depth $4K$.
Extending relabelling by the inverse action of $g$ to a permutation $\sigma(g)$ of all graphs,
$\sigma(1)=1$, gives $\sigma(gh)z=\sigma(g)\sigma(h)z$ at depth $6(k_g+k_h+k_{gh})$ and
$\sigma(g)z\ne z$ at depth $\abs w+4k_g$ for $w$ moved by $g\ne1$; as defects and fixed points are small
on a finite set for large $N$, $W$ is sofic, and so is $V$ by
\cref{lem:facts}(a).

\subsection{Scalar matrices, infranormality and the centralizer}\label{sec:half-infranormal}
This step applies the compression argument of SauersML \cite[lines~11--15]{sauersml2026pair},
\cite[lines~14--25]{sauersml2026compression}, \cite[\S\S2--4]{sauersml2026compressionproof} to the
pair $(V,V_0)$; each $v\in V$ is identified with its basis unit in $K[V]$.

For units $u,w$ and $\{p,q,r\}=\nset3$ the diagonal matrix $d_{pq}(u)$ with
entries $u$ at $p$, $u^{-1}$ at $q$ and $1$ at $r$ is elementary by the Whitehead identity
$x_{pq}(u)x_{qp}(-u^{-1})x_{pq}(u)\,x_{pq}(-1)x_{qp}(1)x_{pq}(-1)=d_{pq}(u)$, and
$[d_{pq}(u),d_{pr}(w)]$ has entry $[u,w]$ at $p$ and $1$ elsewhere; the product over $p$ gives
$[u,w]I\in\EL_3$. As $V$ is generated by commutators (\cref{lem:prefix-generators}(c),(d)) and
$v\mapsto vI$ is a homomorphism, $vI\in P$, and
\[
(vI)\,x_{ij}(r)\,(vI)^{-1}=x_{ij}(vrv^{-1})\qquad(i\ne j).
\]

Restricting tables to the zero half and deleting the first digit gives
$V_0=\{g_0:g\in V\}$, so $V_0$ is finitely generated. A subgroup containing all $g_0,g_1$ ($g\in
V$) and $\rho$ contains $V$: it contains $\rho(00,1)_0\rho^{-1}=(00,10)$ and
$\rho^{-1}(0,11)_1\rho=(01,11)$, whose product is $X$, then $\rho X_0\rho^{-1}=(0,10)$,
$X(0,10)X^{-1}=(00,1)$ and $X_1$, the generators of \cref{lem:prefix-generators}(c). As
$Xg_0X^{-1}=g_1$, the normal closure of $V_0$ contains
every $g_1$, $X$ and $(00,1)$, hence $\rho$; and $g_0,g_1,\rho^{-1}$ carry the zero half into itself,
so they are compressors of $V_0$. Hence the compressors of $V_0$ generate
$V$, and the normal closure of $V_0$ is $V$.

For infranormality let $N$ be generated by the compressors of $H$, so $H\le N$. If $v\in V$
carries the zero half into itself, $vV_0v^{-1}\le V_0$, so $vI$ is a compressor by the displayed
formula; hence $vI\in N$ for all $v\in V$. The set $S$ of $r$ with $x_{ij}(r)\in N$
for all $i\ne j$ is a subring by the root identities $x_{ij}(r)x_{ij}(r')=x_{ij}(r+r')$ and
$[x_{il}(r),x_{lj}(r')]=x_{ij}(rr')$. It contains $K$ and, conjugating $H$
by $vI$, every $vuv^{-1}$ with $u\in V_0$, hence the normal closure $V$ of $V_0$. So $S=K[V]$ and
$N=P$.

Finally let $K\ne0$. Since $X_1$ commutes with $V_0$, $X_1I\in\Cent_P(H)$ by the displayed formula. If
$\Cent_P(H)$ were normal, it would contain $(XI)(X_1I)(XI)^{-1}=X_0I$, which would commute with
$x_{01}(X_{00})\in H$; by the displayed formula $X_0X_{00}X_0^{-1}=X_{00}$ in $K[V]$, hence in $V$ as
$K\ne0$. But $X_0X_{00}X_0^{-1}=(X_1)_0=X_{01}\ne X_{00}$, as $X_1\ne X_0$ and $g\mapsto g_0$ is
injective.

\subsection{The centralizer under representations}

\begin{lemma}\label{lem:finite-centralizer}
Let $P$ be a group, let $H\le P$ and write $C=\Cent_P(H)$; in (a), (b) and (d) let $H$ be
infranormal.
\begin{enumerate}[label=(\alph*)]
\item If $C$ is finite, then $C$ is normal in $P$.
\item If $C$ is not normal in $P$, there are a compressor $t$ of $H$, $z\in C$ and $a\in H$ with
$a\,tzt^{-1}\ne tzt^{-1}a$.
\item For every compressor $t$ of $H$, $z\in C$, $a\in H$, every field $k$, every unital associative
$k$-algebra $R$ of finite dimension over $k$ and every homomorphism $f\colon P\to\units R$ one has
$f(a\,tzt^{-1})=f(tzt^{-1}a)$.
\item If $C$ is not normal in $P$, there is $b\in P\setminus\{1\}$ such that $f(b)=1$ for every field
$k$, every unital associative $k$-algebra $R$ of finite dimension over $k$
and every homomorphism $f\colon P\to\units R$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $t$ is a compressor and $z\in C$, then $t^{-1}zt\in C$, since each $h\in H$ has $tht^{-1}\in H$
commuting with $z$. If moreover $tCt^{-1}\subseteq C$ for all compressors, they normalize $C$; as they
generate $P$, $C$ is normal. (a) For finite $C$ the injection $x\mapsto t^{-1}xt$ of $C$ is onto, so
$tCt^{-1}=C$. (b) Otherwise $tCt^{-1}\subseteq C$ for all compressors. (c) In the same way $y\mapsto f(t)^{-1}yf(t)$ maps the
subspace $M\subseteq R$ commuting with $f(H)$ injectively into itself, hence onto by finite
dimension, so $f(tzt^{-1})\in M$ commutes with $f(a)$. (d) Take $t,z,a$ from
(b) and $b=[a,tzt^{-1}]$, and apply (c).
\end{proof}

\begin{lemma}[{Alekseev--Liu--Thom \cite[Corollary~D, p.~3]{alekseev2026spectral}}]\label{lem:normal-centralizer}
Let $P\colon\Type0$ be a countable group with property~(T) and let $H\le P$ be an infranormal
subgroup with property~(T). If $P$ is hyperlinear, then $\Cent_P(H)$ is normal in $P$.
\end{lemma}

\begin{proof}
Otherwise take $t,z,a$ from \cref{lem:finite-centralizer}(b) and $b=[a,tzt^{-1}]\ne1$. A countable
hyperlinear group with property~(T) has a unitary model in a matrix ultraproduct with a matrix gap
not killing $b$ (\texttt{exists\_matrix\_gap}); under a subgroup with property~(T) the model carries
a maximizing family, a family of contractive matrix families preserved by the subgroup and extremal
for a covariance functional (\texttt{exists\_maximizingFamily}); and then conjugation by the image
of a compressor maps the commutant of the image of $H$ into itself
(\texttt{MaximizingFamily.conj\_mem\_commutant}). So the image of $tzt^{-1}$ commutes with that of
$a$, and $b$ maps to $1$, a contradiction.
\end{proof}

For the projection estimate behind \cref{lem:normal-centralizer} use $\tau=\Tr/d$,
$\langle X,Y\rangle=\tau(X^*Y)$, its norm $\nrm{\cdot}_2$ and
$E_u(X)=\sum_j\nrm{u_jX-Xu_j}_2^2/(4h)$ for $u\in\Uni(d)^h$, $d,h\ge1$.
Write $I(u,\kappa,\alpha,\eps,C)$ if for some projection $r$ with $\tau(1-r)\le\eps$ every
projection $p\le r$ admits a projection $f$ satisfying
\[
 \abs{\tau(f)-\tau(p)}\le\nrm{f-p}_2^2,\qquad
 \kappa\nrm{f-p}_2^2\le C E_u(p),\qquad E_u(f)\le\alpha\tau(p).
\]
For $G\colon\Type0$ call $(S,\kappa)$ a gap pair if $\varnothing\ne S\subseteq G$ is finite,
$\kappa>0$ and $\sum_{s\in S}\nrm{\pi(s)\xi-\xi}^2\ge4\card S\kappa\nrm\xi^2$
for every $\pi$ as in \cref{def:groups}(b) and every $\xi$ orthogonal to its invariant vectors.

\begin{theorem}\label{thm:projection-improvement}
For a gap pair and $\alpha,\eps,\eta>0$ some finite $F\subseteq G$ and $\delta>0$ ensure
$I(U|_S,\kappa,\alpha,\eps,2+\eta)$ for every $d\ge1$ and $U\colon G\to\Uni(d)$ fixing $1$ with
$\nrm{U(gh)-U(g)U(h)}_2^2\le\delta$ for $g,h\in F$.
Thus for a Kazhdan pair $(Q,\kappa_0)$ take any finite nonempty $S\supseteq Q$ and $\kappa=\kappa_0^2/(4\card S)$.
\end{theorem}
\begin{proof}
For $u=U|_S$, $h=\card S$, $T=\tfrac12\mathrm{id}+\sum_j(\Ad u_j+\Ad u_j^{-1})/(4h)$ and $z=T^mp$,
$(2m+1)E_u(z)\le\tau(p)$. For fixed $m\in\N$, $\beta>0$ the gap on orbit Gram limits along
tests exhausting $G$, which is countable since $S$ generates it, bounds sums of $D(X)=\kappa\RePart\langle X,X-T^mX\rangle-E_u(X)$ over orthogonal families
by $\beta\eps$. Remove a maximal orthogonal family violating $D(p)\le\beta\tau(p)$.
Keep $p$ if $E_u(p)\le\alpha\tau(p)$, otherwise use
$\int_0^1\nrm{1_{[t,1]}(z)-p}_2^2\,dt=2\RePart\langle p,p-z\rangle$ and average squared
distance and energy together on $(b,1]$ for small $b,\beta>0$ and large $m$.
One Kazhdan displacement gives the corollary.
\end{proof}
For $1\in S$, since $E_u\ge0$, the corollary gives $I(U|_S,\kappa,\alpha,\eps,9+\eta)$, the projection
estimate behind \cref{lem:normal-centralizer} (\texttt{thm\_unitaryApproximation}), and at $\eta=9$ for $E_u(p)\le\kappa\tau(p)/64$ a
projection $f$ with $\kappa\nrm{f-p}_2^2\le18E_u(p)$, $23\tau(p)/32\le\tau(f)\le41\tau(p)/32$ and
$E_u(f)\le\alpha\tau(p)$; the union with the test of the remaining conclusion of \texttt{thm\_unitaryApproximation} and the smaller
tolerance give both for the same maps.

For genuine representations SauersML bounds the distance from a projection to a commuting projection
through a Kazhdan constant \cite[Proposition~11, (CG36)]{sauersml2026wall} and, in finite dimension, rounds the
conditional expectation onto the commutant at $1/2$ with the squared factor~$2$ and a rank estimate
\cite[(1)--(5)]{sauersml2026round}; \cref{thm:projection-improvement} gives $2+\eta$ under finite tests,
and the order-two equality curve below is exact.
\begin{proposition}[Sharpness of the projection-improvement constant]\label{prop:projection-sharpness}
For any gap pair and homomorphism $U\colon G\to\Uni(d)$, $d\ge1$, put $E=E_{U|_S}$.
Every projection $p$ admits a projection $f$ commuting with $U(G)$ with
$\abs{\tau(f)-\tau(p)}\le\nrm{f-p}_2^2\le2E(p)/\kappa$.
On $G=S=\{1,s\}$ of order two, $(\{s\},2)$ is a Kazhdan pair and the largest $\kappa$ with $(S,\kappa)$ a gap pair is $1/2$.
Take $U(s)=\diag(1,-1)$ and the all-$1/2$ projection $p$. Then $E(p)=1/8$, $\tau(p)=1/2$.
For $\alpha>0$ every projection $f$ with $E(f)\le\alpha\tau(p)$ satisfies
$\nrm{f-p}_2^2/2\ge(2-4\sqrt\alpha)E(p)$, both equalities attained together for each
$0<\alpha\le1/4$. Every projection $f$ commuting with $U(s)$ gives $\nrm{f-p}_2^2/2=2E(p)$.
For real $\eps<1/2$ and $C$, $I(U|_S,1/2,\alpha,\eps,C)$ for all $\alpha>0$ forces $C\ge2$.
\end{proposition}
\begin{proof}
Average the cuts of the orthogonal projection of $p$ onto the commutant, applying the gap to the remainder.
On the order-two group the invariant sum $\xi+\pi(s)\xi$ and sign character give the constants.
Here $E(f)=\abs{f_{01}}^2/2$ and $\nrm{f-p}_2^2=1/2-\RePart f_{01}$, with both bounds attained
by off-diagonals $\sqrt\alpha$ and diagonals $(1\pm\sqrt{1-4\alpha})/2$.
Since $\eps<1/2$ forces $r=1$, $\alpha=((2-C)/8)^2$ excludes uniform $C<2$ even for finite tests, which $U$ passes exactly.
\end{proof}

Under a spectral gap in the tracial ultraproduct, Liu \cite[Theorem~3.2, p.~8]{liu2026nonhyperlinear} and
Alekseev--Liu--Thom \cite[Theorem~2.4, p.~6]{alekseev2026spectral} prove projection improvement for input
projections of small energy, and Gao--Yu--Zhi prove in Lean such a statement for $E(p)\le\kappa\tau(p)/64$
with squared-distance coefficient $36\kappa^{-1}$
\cite[MatrixUltraproduct\allowbreak ProjectionImprovement.lean, lines~41--48]{gao2026thomgame}.
\begin{theorem}\label{thm:tuple-improvement}
Let $\omega$ be any ultrafilter on $\N$, $h,d_n\ge1$, $u_n\in\Uni(d_n)^h$ and $\kappa>0$.
Suppose for every sequence of operator contractions $X_n\in M_{d_n}(\C)$ and $\zeta>0$
some $C_n\in M_{d_n}(\C)$ satisfy $\sup_n\nrm{C_n}_2<\infty$,
$\nrm{u_{j,n}C_n-C_nu_{j,n}}_2\to_\omega0$ for each $j$ and
$\nrm{X_n-C_n}_2^2\le E_{u_n}(X_n)/\kappa+\zeta$ for $\omega$-almost all $n$.
Then for each $\alpha,\eps,\eta>0$, $I(u_n,\kappa,\alpha,\eps,2+\eta)$ holds for $\omega$-almost all $n$.
\end{theorem}
\begin{proof}
For fixed $m$, comparison with $C_n$ gives $D(X_n)/\kappa\le\zeta+o_\omega(1)$ for $u_n$.
Choosing violating contractions gives the eventual uniform bound $D(X)\le2\kappa\zeta$, where $2\kappa\zeta\le\beta\eps$. By the parallelogram identity $D$ on some signed sum of
orthogonal projections, a contraction, dominates their summed values, so the same corner and cut argument applies.
\end{proof}
For $u_n=(1,\diag(1,-1))$ and $\kappa=1/2$ take diagonal parts, giving $\nrm{X_n-C_n}_2^2=2E_{u_n}(X_n)$,
so \cref{prop:projection-sharpness} excludes uniform $C<2$ here too.

\begin{proof}[Proof of \cref{thm:E}]
$V$ is finitely generated by \cref{lem:prefix-generators}(c) and sofic by \cref{sec:half-sofic}.
Property~(T) enters
through a theorem of the group-approximation authors in Lean (compare
\cite[Theorem~1.1]{ershov2009property}): for a finitely generated unital ring $A$ and a group $S$,
both in $\Type0$, every surjection $\EL_n(A)\to S$, $n\ge3$, gives property~(T) for $S$. For a
coefficient ring $L$ in $\Type0$ the subgroup $H_L$ of \cref{def:thompson} with $L$ in place of $K$
is the image of $\EL_3(L[V_0])$, so $\EL_3(L[V])$ and $H_L$ have property~(T) whenever $L[V]$ and
$L[V_0]$ are finitely generated rings.

(1) Infranormality and nonnormality are \cref{sec:half-infranormal}, and $\Cent_P(H)$ is infinite by
\cref{lem:finite-centralizer}(a). Let $L=\Z/n\Z$ for the characteristic $n\ne1$ of $K$. The injection $L\to K$ gives an injection
$\EL_3(L[V])\to P$, and hyperlinearity passes to subgroups (compose models with the injection), so
it suffices that $\EL_3(L[V])$ is not hyperlinear. $L[V]$ and $L[V_0]$ are generated by $1$ and
finite generating sets of $V$, $V_0$ with inverses, so $\EL_3(L[V])$ and $H_L$ have property~(T);
$\EL_3(L[V])$ is countable, and \cref{lem:normal-centralizer} and \cref{sec:half-infranormal},
applied to $H_L$ with $L\ne0$, exclude hyperlinearity.

(2) This is \cref{lem:finite-centralizer}(d).

(3) Then $K$, $K[V]$ and $P$ are countable and $K[V]$, $K[V_0]$ are finitely generated rings, so
$P$ and $H$ have property~(T) and are generated by the finite set of a Kazhdan pair.

(4) The map $A\mapsto\diag(A,1)$, reindexed to $\nset4$, carries $x_{ij}(r)$ to $x_{ij}(r)$ and
gives an injection $P\to\EL_4(K[V])$. By the group-ring theorem \texttt{isLinearSofic\_elementaryGroup} of
\texttt{B0062/Linear/Main.lean}, shipped in B0190 and B0191 \cite{clarelab2026linear},
$\EL_4(K[G])$ is linear sofic over $k$ for every sofic $G$; take $G=V$ and restrict
(\cref{lem:facts}(a)).

Arzhantseva and P\u{a}unescu ask whether every linear sofic group is sofic
\cite[Question~8.5, p.~20]{arzhantseva2012linear}, and Stolz lists the same question
\cite[p.~15]{stolz2013properties}. SauersML gave earlier examples using perfect compression pairs
\cite[Statement, lines~15--24]{sauersml2026everychar}; Li gave a different dyadic construction
\cite[Theorem~1.1, p.~3]{li2026dyadic}. A sofic group is hyperlinear through the permutation
matrices of its models, so by (1) the group $\EL_3(K[V])$ is not sofic for any nonzero
commutative unital ring $K\colon\Type0$. For a field $k$ let $\Gamma_k=\EL_3(\Z[V])$ in
characteristic $0$ and $\Gamma_k=\EL_3(\F_p[V])$ in characteristic $p$; by (1), (3) and (4) for
$\Z\to k$ or $\F_p\to k$, $\Gamma_k\colon\Type0$ is a countable finitely generated group with
property~(T) that is linear sofic over $k$ and neither hyperlinear nor sofic.
\end{proof}

\section{Simplicity and five explicit generators}\label{sec:roots}

This section proves \cref{prop:simplicity} and \cref{prop:G}, used in the proof of \cref{thm:B}. For a matrix $g$ we write $g_{ab}$ for its entries, indices being taken in $\nset5$.

The root identities used throughout are $x_{ij}(a)x_{ij}(b)=x_{ij}(a+b)$,
$[x_{ij}(a),x_{jk}(b)]=x_{ik}(ab)$ for distinct $i,j,k$, and the commutation of $x_{ij}(c)$ with
$x_{kl}(c')$ for $j\ne k$ and $l\ne i$; they are those of the group-approximation authors
\cite{groupapproximation2026ga}, used through their library \texttt{GroupApproximation/}, distributed with batch B0062 \cite{clarelab2026b0062} and with batch B0187 \cite{clarelab2026math}.

\subsection{Central and elementary elements}\label{sec:roots-centre}

\begin{lemma}\label{lem:elementary-centre}
Let $R$ be a ring.
\begin{enumerate}[label=(\alph*)]
\item An element $x\in\EL_5(R)$ is central if and only if $x=rI$ for some $r\in\centre R$.
\item The map $R\to\Pj R$, $a\mapsto x_{01}(a)\centre{\EL_5(R)}$, is injective; in particular
$\Pj R$ is infinite if $R$ is infinite.
\item Let $G$ be a group and $f\colon G\to\units R$ a homomorphism such that for every $g\in G$
there are $a,b\in\units R$ with $f(g)=[a,b]$. Then $\diag(f(g),1,1,1,1)\in\EL_5(R)$ for every $g$,
$g\mapsto\diag(f(g),1,1,1,1)$ is a homomorphism $G\to\EL_5(R)$, and if $f$ is injective, so is its
composite with $\EL_5(R)\to\Pj R$.
\item If $R$ is simple, $\varphi\colon\EL_5(R)\to S$ is a homomorphism to a group and
$\varphi(x_{ij}(a))=1$ for some $i\ne j$ and $a\ne0$, then $\varphi$ is trivial.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A central $x$ commutes with every $x_{ij}(r)=I+E_{ij}(r)$, hence with every $E_{ij}(r)$; for
coefficient $1$ this makes $x$ a scalar matrix $rI$, and entry $(0,1)$ of $E_{01}(a)x=xE_{01}(a)$ gives
$ar=ra$. Conversely a scalar matrix with central coefficient is central in $M_5(R)$.
(b) If $x_{01}(a)$ and $x_{01}(b)$ agree modulo the centre, then $x_{01}(a-b)=x_{01}(a)x_{01}(b)^{-1}$
is central, hence scalar by (a), and its entry $(0,1)$ gives $a=b$.
(c) For $u\in\units R$ and $i\ne j$, $x_{ij}(u)x_{ji}(-u^{-1})x_{ij}(u)\cdot
x_{ij}(-1)x_{ji}(1)x_{ij}(-1)$ is the diagonal matrix with $u$ at $i$, $u^{-1}$ at $j$ and $1$
elsewhere; the commutator of these for $(0,1,a)$ and $(0,2,b)$ is $\diag([a,b],1,1,1,1)$. If
$\diag(f(g),1,1,1,1)=rI$, position $1$ gives $r=1$, so $f(g)=1$.
(d) The $a$ with $\varphi(x_{ij}(a))=1$ for all $i\ne j$ form a two-sided ideal by the first root
identity and $x_{ij}(ca)=[x_{ik}(c),x_{kj}(a)]$, $x_{ij}(ac)=[x_{ik}(a),x_{kj}(c)]$ for a third
index $k$. With $c=1$ they move a killed coefficient from $(i,j)$ to $(i,k)$, $(i',k)$ and
$(i',j')$ for $k\notin\{i,i'\}$, omitting unnecessary moves. So the ideal contains
the given $a$, hence is $R$, and the $x_{ij}(a)$ generate $\EL_5(R)$.
\end{proof}

\subsection{Simplicity of the projective group}\label{sec:roots-simplicity}

In this subsection $A$ is a simple von Neumann regular ring with a faithful Sylvester rank $r$,
$\beta\colon\N\to A$ is surjective, and $D=D_\beta$ of \cref{sec:code}, with the scalar embedding
$s\colon A\to D$, the translations $T_t$ and the entries $F_{zy}$ of operators. By
\cref{prop:ideals-centre} the ring $D$ is simple and infinite.

\begin{proposition}\label{prop:simplicity}
In this setting the group $\Pj D$ is simple.
\end{proposition}

\begin{proof}
The group $\Pj D$ is infinite by \cref{lem:elementary-centre}(b), hence nontrivial. For a normal
subgroup $N\ne1$ let $\varphi\colon\EL_5(D)\to\Pj D/N$ be the composite of the two quotient maps; a
lift of a nontrivial element of $N$ is a noncentral element of $\ker\varphi$, and it suffices to
show that $\varphi$ is trivial.

If $\ker\varphi$ were diagonal, then for $g\in\ker\varphi$ and $t=x_{ij}(c)$ comparing diagonal
entries in $(tgt^{-1})t=tg$ gives $tgt^{-1}=g$, so $g$ would be central. Hence $\ker\varphi$ contains $g$ with $g_{li}\ne0$ for some $l\ne i$. Choose $z,x_0\in\Z$ with
$(g_{li})_{zx_0}\ne0$ and put $t=x_0-z$; then $(T_tg_{li})_{x_0x_0}=(g_{li})_{zx_0}\ne0$.
Conjugating $g$ by the diagonal matrix with $T_t$ at $l$, $T_{-t}$ at a third index and $1$
elsewhere, which lies in $\EL_5(D)$ by the proof of \cref{lem:elementary-centre}(c), we may assume
$b\ne0$ for $b=(g_{li})_{x_0x_0}$.

Choose $j,h,k$ such that $i,l,j,h,k$ are distinct. By
\cref{prop:ideals-centre} there is $p\in D$ with $p^2=p$, $ps(e)=s(e)p$ and
$s(e)p=0\Rightarrow e=0$ for all $e\in A$, and
\[
pg_{ii}p=s(a)p,\quad pg_{li}p=s(b)p,\quad p(g^{-1})_{jh}p=s(c)p,\quad p(g^{-1})_{jk}p=s(d)p,
\]
where $a,c,d\in A$ are the entries at $(x_0,x_0)$ of the three other operators.

We use three facts about $A$. First, for $b\ne0$ there are $x\ne0$ and $z$ with $xa+zb=0$: with
$bub=b$ and $CeC=C$ for $C=a(1-ub)$ take $x=1-Ce$, $z=-xau$, and $x\ne0$ by the direct finiteness
of \cref{sec:ranks-levels}. Second, for all $c,d$ there are $y,w$, not both zero, with $cy+dw=0$:
with $cuc=c$ take $(1-uc,0)$ if $uc\ne1$ and $(-ud,1)$ otherwise. Third, for $y,x\ne0$ some $v$
has $yvx\ne0$, as the two-sided ideal of the $z$ with $zAx=0$ does not contain $1$.

Take $x,z$ and $y,w$ for the entries $a,b$ and $c,d$ by the first two facts. Interchanging $h$ with
$k$ and $y$ with $w$ if necessary, we may assume $y\ne0$, and by the third fact choose $v$ with
$yvx\ne0$. Since $p$ commutes with $s(A)$,
\[
s(x)p\,g_{ii}p+s(z)p\,g_{li}p=s(xa+zb)p=0,\qquad
p(g^{-1})_{jh}\,s(yv)p+p(g^{-1})_{jk}\,s(wv)p=s((cy+dw)v)p=0,
\]
and $s(yv)p\cdot s(x)p\cdot p=s(yvx)p\ne0$. The elimination of the next paragraph, applied with
$s(x)p,s(z)p,s(yv)p,s(wv)p$ in place of $x,z,y,w$, shows that $\varphi$ is trivial.

Let $g\in\ker\varphi$, let $i,l,j,h,k$ be distinct and let $p,x,z,y,w\in D$
satisfy
\[
xg_{ii}p+zg_{li}p=0,\qquad p(g^{-1})_{jh}y+p(g^{-1})_{jk}w=0,\qquad yxp\ne0.
\]
Put $X=E_{ji}(x)+E_{jl}(z)$, $Y=E_{hj}(y)+E_{kj}(w)$ and $Z=E_{ij}(p)$. Then
$X^2=Y^2=Z^2=XY=ZY=0$, and $I+X=x_{ji}(x)x_{jl}(z)$, $I+Y=x_{hj}(y)x_{kj}(w)$ and $I+Z=x_{ij}(p)$
lie in $\EL_5(D)$. For square-zero $U,V$ with $VU=0$ one has $(I+U)^{-1}=I-U$ and
$[I+U,I+V]=I+UV$. Hence $q=[I+Y,I+X]=I+YX$ with $(YX)^2=0$. The two relations say
$XgZ=E_{jj}(xg_{ii}p+zg_{li}p)=0$ and $Zg^{-1}Y=E_{ij}(p(g^{-1})_{jh}y+p(g^{-1})_{jk}w)=0$, so
$YX\cdot gZg^{-1}=0=gZg^{-1}\cdot YX$, and $q$ commutes with $g(I+Z)g^{-1}=I+gZg^{-1}$. Applying
$\varphi$ and $\varphi(g)=1$, the image of $q$ commutes with $\varphi(I+Z)$, so $\varphi$ kills
\[
[q,I+Z]=I+YXZ=I+E_{hj}(yxp)+E_{kj}(wxp).
\]
For $t=x_{kh}(1)$ the matrix $C=YXZ$ satisfies $C^2=0$ and $CE_{kh}(1)=0$, so
$[t,I+C]=I+E_{kh}(1)C=x_{kj}(yxp)$ is killed by $\varphi$. As $yxp\ne0$ and $D$ is simple,
\cref{lem:elementary-centre}(d) shows that $\varphi$ is trivial.
\end{proof}

For comparison, the group-approximation authors prove that $\EL_\iota(R)/\centre{\EL_\iota(R)}$ is
simple for a simple ring $R$ and $\card\iota\ge3$ whenever, for every finite $F\subseteq R$, the
elements $y$ with $ty=0$ and $tFy=0$ for some $t\ne0$ generate $R$ as a nonunital ring
\cite[\texttt{SimpleModCentre.lean}, lines 327--361]{groupapproximation2026simplemodcentre}.

\subsection{Five generators}\label{sec:roots-generators}

For a ring $R$ and $a,b\in R$ put
\[
\gamma_0=x_{01}(1)x_{32}(a)x_{42}(b),\quad \gamma_1=x_{12}(1),\quad \gamma_2=x_{23}(1),\quad
\gamma_3=x_{34}(1),\quad \gamma_4=x_{40}(1)
\]
in $\EL_5(R)$.

\begin{proposition}\label{prop:G}
Let $R$ be a ring of type $\Type v$ and $a,b\in R$ such that the subring generated by $a,b$ is $R$.
For every group $H$ of type $\Type u$ and every surjective homomorphism $\pi\colon\EL_5(R)\to H$,
the elements $\pi(\gamma_0),\dots,\pi(\gamma_4)$ generate $H$. In particular
$\gamma_0,\dots,\gamma_4$ generate $\EL_5(R)$, and if $R$ is generated as a ring by two elements,
every such $H$ is generated by five elements.
\end{proposition}

\begin{proof}
Write $u_{ij}=x_{ij}(1)$. We first show that a subgroup $K$ of $\GL_5(R)$ containing
$\gamma_0,\dots,\gamma_4$ contains $\EL_5(R)$. In any group $[xy,z]=[x,z]$ if $y$ commutes with
$z$, and $[x,yz]=[x,y]$ if $x$ commutes with $z$. The factors $x_{32}(a),x_{42}(b)$ commute with
$u_{12}$ and with $u_{40}$, so
\[
[\gamma_0,u_{12}]=[u_{01},u_{12}]=u_{02},\qquad [u_{40},\gamma_0]=[u_{40},u_{01}]=u_{41}.
\]
Each triple $ijk$ in the list $341,231,021,023,034,340,230,120$ gives $u_{ik}=[u_{ij},u_{jk}]$ from
roots already obtained, in this order. Thus $K$ contains $u_{0j}$ and $u_{i0}$ for all
$i,j\ne0$, hence every $u_{ij}=[u_{i0},u_{0j}]$. Now $d=u_{01}^{-1}\gamma_0=x_{32}(a)x_{42}(b)
=x_{42}(b)x_{32}(a)$ lies in $K$; since $u_{13}$ commutes with $x_{42}(b)$ and $u_{14}$ with
$x_{32}(a)$, we get $[u_{13},d]=x_{12}(a)$ and $[u_{14},d]=x_{12}(b)$ in $K$.

If $x_{12}(c)\in K$, then $x_{1j}(c)=[x_{12}(c),u_{2j}]$ for $j\notin\{1,2\}$,
$x_{ij}(c)=[u_{i1},x_{1j}(c)]$ for distinct $i,j\ne1$, and $x_{i1}(c)=[x_{il}(c),u_{l1}]$ for
$l\notin\{i,1\}$, so $c$ lies in the set of $c$ with $x_{ij}(c)\in K$ for all $i\ne j$. This set is a
subring: it contains $1$, it is closed under sums and negatives by the first root identity, and under
products by $[x_{il}(c),x_{lj}(c')]=x_{ij}(cc')$. It contains $a$ and $b$, hence equals $R$, and
$K$ contains the generators of $\EL_5(R)$.

Let $K$ be the preimage under $\pi$ of the subgroup generated by the $\pi(\gamma_m)$, viewed in
$\GL_5(R)$. It contains $\gamma_0,\dots,\gamma_4$, hence $\EL_5(R)$. Every element of $H$ is
$\pi(y)$ for some $y\in\EL_5(R)\subseteq K$, so it lies in that subgroup. For the last assertion
choose a generating pair $a,b$ first.
\end{proof}

\section{Rank distance modulo the centre}\label{sec:metric}

This section constructs the rank metric on $\Pj D$ used in \cref{thm:B}, through a realization of
$D$ that keeps the centre central and the tensor conjugation $X\otimes(X^{-1})^{\mathsf T}$. For a finite
field $k$ and a simple unital $k$-algebra $R$ with centre $k$ and a unital rank model, SauersML
\cite[\S3, Proposition~3]{sauersml2026crossed} shows that $\EL_m(R)$, $m\ge2$, and its quotient by
the central scalars are linear sofic over $k$, using $A\otimes(A^{-1})^{\mathsf T}$ and the upper
bound $2N\rk(A-B)$ for the adjoint difference in size $N$.

Throughout, $k$ is a field, $\omega$ an ultrafilter on $\N$, $n\colon\N\to\N$, and $\Ult$, $\rU$
and $\pi$ are as in \cref{sec:regular}; in \cref{lem:ultraproduct-centre}(b) some $n_i$ may be $0$, with
the same definitions and $\rk(X_i)/n_i$ read as $0$ when $n_i=0$.

\subsection{The centre of a rank ultraproduct}\label{sec:metric-centre}

\begin{lemma}\label{lem:ultraproduct-centre}
\begin{enumerate}[label=(\alph*)]
\item For every $m\in\N$ and $X\in M_m(k)$ there are $c\in k$ and $H\in M_m(k)$ with
$\rk(X-cI)\le4\rk(HX-XH)$.
\item An element $x\in\Ult(k,n,\omega)$ is central if and only if $x=\pi((c_iI_{n_i})_i)$ for
some $c\colon\N\to k$.
\item Let $A$ be a ring, $\beta\colon\N\to A$ surjective, $D$ the ring envelope of $\beta$ of
\cref{sec:code} with its scalar embedding $s\colon A\to D$, let $n_i>0$ for all $i$, and let
$f\colon A\to\Ult(k,n,\omega)$ be an injective ring homomorphism with $f(z)$ central for every
central $z\in A$. Let $\langle\cdot,\cdot\rangle\colon\N\times\N\to\N$ be the bijection
with $\langle m,i\rangle=i^2+m$ for $m<i$ and $\langle m,i\rangle=m^2+m+i$ for $m\ge i$,
$n'_{\langle m,i\rangle}=2^mn_i$, and $\omega'$ the image under it of the ultrafilter
containing $J\subseteq\N^2$ if and only if $\{m:\{i:(m,i)\in J\}\in\omega\}\in\eta$, where we put
$\eta=\mathcal U$, the free ultrafilter of \cref{thm:extension}. Then there is an injective ring
homomorphism $F\colon D\to\Ult(k,n',\omega')$ with $F(z)$ central for every central $z\in D$ and
$\erk{F(s(a))}{r'}=\erk{f(a)}{\rU}$ for all $a\in A$, where $r'$ is the rank $\rU$ of
$\Ult(k,n',\omega')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We induct on the dimension of the space $V$ on which $X$ acts. For a projection $p$ onto a
subspace $U$ the Sylvester inequality gives $\rk E\le\rk(pE|_U)+2(\dim V-\dim U)$, and
$\rk(pE|_U)<\rk E$ if $Ex\ne0=pEx$ for some $x$. For scalar $X$ take $H=0$. Otherwise take $x$ with
$x,Xx$ independent, the projection $p$ along $\spn(x,Xx)$ onto a complement $U$, $c,C$ for
$T=pX|_U$ by induction, a linear form $\phi$ with $\phi(x)=0$, $\phi(Xx)=1$, and
$H(z)=C(pz)+\phi(z-pz)Xx$. Then $p(HX-XH)|_U=CT-TC$, $p(X-c)|_U=T-c$ and $(HX-XH)x=Xx\ne0=pXx$, so
$\rk(X-c)\le\rk(T-c)+4\le4\rk(CT-TC)+4\le4\rk(HX-XH)$.

(b) If $x$ is central with representative $(X_i)_i$, choose $c_i,H_i$ by (a). Then
$\pi(H)x-x\pi(H)=0$, so $(H_iX_i-X_iH_i)_i$ and by (a) also $(X_i-c_iI_{n_i})_i$ are negligible.
Conversely scalar sequences commute with all sequences.

(c) The representatives $\theta_i(a)$ of $f(a)$ have negligible defects and realize the Sylvester
rank $\rho=f^*\rU$ (\cref{prop:ultraproduct}). The construction in the proof of
\cref{prop:paired-models}(b), applied to the $\theta_i$, gives maps $D\to M_{n'_j}(k)$ with
negligible defects along $\omega'$ that realize the extension $\widehat\rho$ of
\cref{thm:extension}, hence a ring homomorphism $F$ with $F^*r'=\widehat\rho$; so $s^*F^*r'=\rho$,
which implies the asserted equality of entry ranks. As $\rho$ is faithful
(\cref{prop:ultraproduct}(b), $f$ injective), so is $F^*r'$ by the faithfulness clause of
\cref{prop:ideals-centre}, and $F$ is injective. A central $z\in D$ is $s(a)$ with $a$ central
(\cref{prop:ideals-centre}), so by (b) $(\theta_i(a)-c_iI_{n_i})_i$ is negligible for some $c$. Let
$p_z$ be the expression chosen for $z=s(a)$. The expressions $p_z$ and $\langle a\rangle$ have the
same evaluation. Set $Y_m=\mathcal T_m(p_z)$ and $Z_m=\mathcal T_m(\langle a\rangle)$. The column
estimate in the proof of \cref{lem:relations}(b) gives $K$ with $\rho(Y_m-Z_m)\le K$ for all $m\ge1$. The level-$m$
model of $z$ minus $c_iI_{2^mn_i}$ has the blocks $\theta_i((Y_m)_{st})-\delta_{st}c_iI_{n_i}$, which
differ negligibly from $\theta_i((Y_m-Z_m)_{st})$; its normalized rank has $\omega$-limit at most
$2^{-m}K$. Hence along $\omega'$ the model of $z$ differs negligibly from a scalar sequence, and
$F(z)$ is central by (b).
\end{proof}

\subsection{Distances in the projective group}\label{sec:metric-distance}

\begin{proposition}\label{prop:F-metric}
Let $R$ be a ring, $G$ a group, $n_i>0$ for all $i$, and $f\colon R\to\Ult(k,n,\omega)$ an
injective ring homomorphism with $f(z)$ central for every central $z\in R$. Let
$\iota\colon G\to\units R$ be an injective homomorphism such that for every $g\in G$ there are
$a,b\in\units R$ with $[a,b]=\iota(g)$, and let $d\colon G\times G\to\R$ satisfy
$\erk{f(\iota(g))-f(\iota(g'))}{\rU}=d(g,g')$ for all $g,g'$. Then there are a rank metric $e$
over $k$ on $\Pj R$ and an injective homomorphism $j\colon G\to\Pj R$ such that for all $g,g'\in G$
\[
\tfrac8{25}\,d(g,g')\le e(j(g),j(g'))\le\tfrac25\,d(g,g').
\]
\end{proposition}

\begin{proof}
We first represent $\Pj R$ faithfully. For $a>0$ and $X\in M_a(\Ult(k,n,\omega))$ let
$\Phi_a(X)\in\Ult(k,an,\omega)$ be the image of the flattened matrices $\flt(\rho_i(X))$, where
$\rho_i$ takes the chosen representatives entrywise. A sequence of $a\times a$ block matrices with
blocks of size $n_i$ is negligible if and only if every block sequence is, so $\Phi_a$ is an
injective ring homomorphism, and $\Phi_a(zI_a)=\pi((c_iI_{an_i})_i)$ is central for central
$z=\pi((c_iI_{n_i})_i)$ (\cref{lem:ultraproduct-centre}(b)). Hence $\Psi(g)=\Phi_5(f(g))$ defines
an injective homomorphism $\EL_5(R)\to\units{\Ult(k,5n,\omega)}$, and $\Psi(g)$ is central if and
only if $g$ is: one direction by injectivity, the other because a central $g$ equals $zI$ with
$z\in\centre R$ by \cref{lem:elementary-centre}(a).

For sizes $N_i>0$ and $x,y\in\Ult(k,N,\omega)$ with representatives $X,Y$ let
$\tau(x,y)=\pi((X_i\otimes Y_i^{\mathsf T})_i)\in\Ult(k,N^2,\omega)$. As
$\rk(X\otimes Y^{\mathsf T})=\rk X\rk Y$, $\tau$ does not depend on the representatives and
$x\mapsto\tau(x,1)$ is injective; moreover $\tau(x,y)\tau(u,v)=\tau(xu,vy)$ and $\tau(1,1)=1$. If
$\tau(x,1)=\tau(1,x)$, then $\tau(yx,1)=\tau(y,x)=\tau(xy,1)$ for all $y$, so $x$ is central;
conversely scalar sequences satisfy this identity. So $t(x)=\tau(x,x^{-1})$ is a homomorphism on
units whose kernel is the set of central units. For $N=5n$ the
kernel of $t\circ\Psi$ is $\centre{\EL_5(R)}$, giving an injective homomorphism
$\varpi\colon\Pj R\to\units{\Ult(k,(5n)^2,\omega)}$.

Let $j(g)$ be the class of $\diag(\iota(g),1,1,1,1)$, injective by
\cref{lem:elementary-centre}(c), and $e(x,y)=\erk{\varpi(x)-\varpi(y)}{r''}$ for the rank $r''$
of $\Ult(k,(5n)^2,\omega)$, a rank metric by \cref{lem:units}(b). With $J(x)=\Phi_5(\diag(x,1,1,1,1))$
and $u_g=f(\iota(g))$ one has $\varpi(j(g))=\tau(J(u_g),J(u_g^{-1}))$ and
$J(\pi(X))=\pi((\diag(X_i,I,I,I,I))_i)$.

It remains to count blocks. For $X,Y,U,V\in M_m(k)$ let $\Delta=\rk(X-U)+\rk(Y-V)$ and
$\Lambda(X)=\diag(X,I,I,I,I)$. After reindexing, $\Lambda(X)\otimes\Lambda(Y)-\Lambda(U)\otimes\Lambda(V)$
is block diagonal with $25$ blocks: sixteen vanish, four equal $(X-U)\otimes I_m$, four equal
$I_m\otimes(Y-V)$, and one is $X\otimes Y-U\otimes V=(X-U)\otimes Y+U\otimes(Y-V)$, of rank at most
$m\Delta$. Hence
\[
\rk(\Lambda(X)\otimes\Lambda(Y)-\Lambda(U)\otimes\Lambda(V))=\rk(X\otimes Y-U\otimes V)+4m\Delta
\in[4m\Delta,5m\Delta].
\]
Apply this to representatives, with transposes in the second factor
($\Lambda(Y)^{\mathsf T}=\Lambda(Y^{\mathsf T})$), divide by $(5n_i)^2$ and pass to the limit: the
entry rank of $\tau(J(x),J(y))-\tau(J(u),J(v))$ lies between $\tfrac4{25}$ and $\tfrac5{25}$ times
$\erk{x-u}{\rU}+\erk{y-v}{\rU}$. Finally, for units of a ring with a Sylvester rank $r$,
$x^{-1}-u^{-1}=x^{-1}(u-x)u^{-1}$ gives $\erk{x^{-1}-u^{-1}}r\le\erk{x-u}r$, with equality by
symmetry. For $x=u_g$, $y=u_g^{-1}$, $u=u_{g'}$, $v=u_{g'}^{-1}$ the sum is $2d(g,g')$, which
gives both bounds.
\end{proof}

For $N\ge1$ let $A_N=\diag(-1,1,\dots,1)\in M_N(\Q)$ and, for invertible $A\in M_N(\Q)$,
\[
\ell(A)=\rk(A-I)/N,\qquad L(A)=\dim_\Q\im\bigl(Y\mapsto AYA^{-1}-Y\bigr)/N^2,
\]
with $Y$ ranging over $M_N(\Q)$.

\begin{proposition}\label{prop:F-constants}
For every $n\in\N$ with $n>0$,
\[
\ell(A_n)=\frac1n,\qquad \frac{L(A_{5n})}{\ell(A_n)}=\frac{10-2/n}{25}.
\]
\end{proposition}

\begin{proof}
$A_N^2=I$, so $A_N^{-1}=A_N$, and $A_n-I=\diag(-2,0,\dots,0)$ has rank $1$. In the coordinates
$Y_{ij}$ the defect acts by $(A_NYA_N-Y)_{ij}=(\sigma_i\sigma_j-1)Y_{ij}$, where $\sigma_0=-1$ and
$\sigma_i=1$ for $i\ne0$, so the dimension of its image is the number of pairs with exactly one of
$i,j$ equal to $0$, that is $2(N-1)$. For $N=5n$ the ratio is $2(5n-1)/(25n^2)\cdot n=(10-2/n)/25$.
\end{proof}

For $n=1$ the ratio $L(A_{5n})/\ell(A_n)$ equals $8/25$, and as $n\to\infty$ it tends to $2/5$:
these values of the sign-flip family are the two constants of \cref{prop:F-metric}.

\section{The simultaneous embeddings}\label{sec:joint}

\subsection{The joint nonsofic targets}\label{sec:joint-J}

Let the \emph{joint step} be the assertion of \cref{thm:B} with the following deleted: the
non-hyperlinearity of $S$, $\units D$, $\units B$; the linear soficity of $S$; the assertions that
$u_r$ and $u_{i^*r}$ are rank metrics and the identity relating them; the homomorphisms $h_j$ with
all assertions on them, in whose place $f_j(g)=\units i(aba^{-1}b^{-1})$ for some $a\in\units B$;
and the bound $8/75$. Quantifiers, witnesses, their order and all other assertions are unchanged.

\begin{proof}[Proof of \cref{thm:B}]
Let $k$ be a field in $\Type v$. If every $G_j$ is linear sofic over $k$, \cref{lem:separation}
gives rank metrics $d_j$ with $d_j(g,1)\ge1/3$ for $g\ne1$; so it suffices to treat given rank
metrics $d_j$ over $k$.

The witness is adjoined first. The group $\Gamma_k$ of the proof of \cref{thm:E} is countable,
linear sofic over $k$ and not hyperlinear, and by \cref{lem:separation}(b) it has a rank metric
$e_0$ over $k$. \Cref{prop:one-group} gives a countable group $A$ with a rank metric $\alpha$ over
$k$ and injective $\mu_j\colon G_j\to A$ with $\alpha(\mu_jg,\mu_jg')=d_j(g,g')$, and the joining
step after the proof of \cref{lem:facts}, applied to $(A,\alpha)$ and $(\Gamma_k,e_0)$, gives a
countable group $L_0$ with a rank metric $t_0$ over $k$ and injective $l\colon A\to L_0$,
$q\colon\Gamma_k\to L_0$ preserving the metrics. Put $\psi_j=l\circ\mu_j$; it is injective and
$t_0(\psi_jg,\psi_jg')=d_j(g,g')$. We prove the joint step, for which as above it suffices to treat
countable groups $G'_j$ with given rank metrics $d'_j$ over $k$, and then apply it to the constant
sequence $(L_0,t_0)$.

By \cref{prop:one-group}, \cref{lem:facts}(b) and the joining step after its proof there are a
countable nonsofic group $L$ of type $\Type v$, a rank metric $t$ on $L$ over $k$ and injective
homomorphisms $\lambda_j\colon G'_j\to L$ with $t(\lambda_jg,\lambda_jg')=d'_j(g,g')$. Take
$\omega,n,f,b$ from \cref{lem:exceptional-block} for $(L,t)$ and $a_x$ with
$a_xba_x^{-1}b^{-1}=f(x)$. \Cref{lem:countable-closure} in $\Ult=\Ult(k,n,\omega)$, regular with
strict comparison by \cref{prop:ultraproduct}, applied to all $f(x),a_x,a_x^{-1},b,b^{-1}$, gives a
countable von Neumann regular subring $B\subseteq\Ult$ with $\centre B\subseteq\centre\Ult$ and strict
comparison for $\rho=\rU|_B$. By \cref{prop:ultraproduct}(b), \cref{prop:paired-models}(a) and
\cref{lem:countable-closure}(b), $\rho$ is a faithful, matrix-realizable and unique Sylvester rank
on $B$. $B$ is simple since $\rho$ is
faithful with strict comparison. As $f(x)^{-1}=f(x^{-1})$, $f$ gives an injective homomorphism
$h\colon L\to\units B$ with $\erk{h(x)-h(y)}{\rho}=t(x,y)$, and every $h(x)$ is $[a,b]$ for some
$a\in\units B$.

Choose a surjection $\beta\colon\N\to B$ with $\beta_0=\beta_1=0$, and let $i\colon B\to D$ be the
injective homomorphism into the ring envelope of $\beta$ (\cref{prop:two-generators}). Then $D$ is generated by
two elements, hence countable, it is infinite and simple, $\centre D=i(\centre B)$
(\cref{prop:ideals-centre}), and $i$ has the dyadic property (\cref{prop:density}). By
\cref{thm:extension}, $i$ is a rank homeomorphism $\Phi$; put $r=\Phi^{-1}(\rho)$. If $r_1$ is a
Sylvester rank on $D$, then $\Phi(r_1)=i^*r_1$ is a Sylvester rank on $B$, hence
$\Phi(r_1)=\rho=\Phi(r)$ and $r_1=r$. As $i^*r=\rho$ is faithful and matrix-realizable, so is $r$
(the faithfulness clause of \cref{prop:ideals-centre}, \cref{prop:paired-models}(b)). Put
$f'_j=\units i\circ h\circ\lambda_j$, which is injective. As $i$ is additive,
$\erk{f'_jg-f'_jg'}{r}=\erk{h\lambda_jg-h\lambda_jg'}{\rho}=d'_j(g,g')$, and
$h(\lambda_jg)=[a,b]$ gives $f'_j(g)=\units i([a,b])$.

By \cref{prop:simplicity}, applied to $\rho$ on the regular ring $B$, $\Pj D$ is simple. Since $B$
was constructed with $\centre B\subseteq\centre\Ult$, central elements of $B$ are central in $\Ult$;
so \cref{lem:ultraproduct-centre}(c) applies to $B\subseteq\Ult$ and $\beta$, with $s=i$, and gives an
injective $F\colon D\to\Ult(k,n',\omega')$ with positive sizes that maps $\centre D$ into the centre
and satisfies $\erk{F(i(y))}{r'}=\erk{y}{\rho}$ for $y\in B$. So $\units D$ is linear sofic over $k$
by \cref{lem:units}(b),(c), and so is $\units B$ by \cref{lem:facts}(a) applied to $\units i$.

The group $\Pj D$ is countable, as $D$ is, and infinite by \cref{lem:elementary-centre}; let
$\sigma\colon S\to\Pj D$ be an isomorphism from a group $S$ of type $\Type0$. A generating pair of
$D$ gives a surjection $\Zfree2\to D$, and lifting coefficients of the $x_{pq}(c)$ makes
$\EL_5(\Zfree2)\to\EL_5(D)$ surjective. Since $\Zfree2$ is finitely generated and $5\ge3$, the
Kazhdan input of the proof of \cref{thm:E} makes the quotient $S$ finitely generated with
property~(T). Killing $X_3,\dots,X_m$ gives the surjections from $\EL_5(\Zfree m)$, $m\ge2$, and
\cref{prop:G}, applied to $\EL_5(D)\to\Pj D\to S$, five generators.

By \cref{prop:F-metric}, applied to $F$, to $\units i\circ h$, whose values $i([a,b])=[i(a),i(b)]$
are commutators in $\units D$, and to $t(x,y)=\erk{h(x)-h(y)}{\rho}=\erk{F(i(h(x)-h(y)))}{r'}$, there
are a rank metric $e_P$ over $k$ on $\Pj D$ and an injective homomorphism $j_P\colon L\to\Pj D$
with $\tfrac8{25}t(x,y)\le e_P(j_Px,j_Py)\le\tfrac25t(x,y)$. Put $\psi=\sigma^{-1}\circ j_P$,
$\iota'_j=\psi\circ\lambda_j$ and $e(x,y)=e_P(\sigma x,\sigma y)$, a rank metric; the
inequalities for $\iota'_j$ follow from $t(\lambda_jg,\lambda_jg')=d'_j(g,g')$. By \cref{lem:facts}(a), $\units B$, $\units D$ and $S$ are nonsofic in
turn, since $h$, $\units i$ and $\psi$ are injective and $L$ is nonsofic. This proves the joint step.

Apply the joint step to the constant sequence $(L_0,t_0)$, obtaining
$D,r,(\phi_m),B,i,b,S,e,(\kappa_m)$, and put $\phi=\phi_0$, $\kappa=\kappa_0$. As $\units i$ is an
injective homomorphism whose image contains each $\phi(x)=\units i([a,b])$, $\phi=\units i\circ\eta$
for a unique map $\eta$ to $\units B$, an injective homomorphism as $\phi$ is one. As $\kappa\circ q$, $\phi\circ q$ and $\eta\circ q$ are
injective, $\Gamma_k$ is not hyperlinear and hyperlinearity passes to subgroups (proof of
\cref{thm:E}), none of $S$, $\units D$, $\units B$ is hyperlinear. Keep $D,r,B,i,b,S,e$ and put
$f_j=\phi\circ\psi_j$, $\iota_j=\kappa\circ\psi_j$, $h_j=\eta\circ\psi_j$. The assertions on
$D,r,B,i,S,e$ alone are those of the joint step. The maps $f_j,\iota_j,h_j$ are injective,
$\units i\circ h_j=f_j$, and the joint step at the pair $\psi_jg,\psi_jg'$ gives
$u_r(f_jg,f_jg')=d_j(g,g')$, the two inequalities for $\iota_j$, and $h_j(g)=[a,b]$ with the same $b$
throughout.

It remains to prove the other deleted assertions.
$S$ is linear sofic over $k$ by \cref{lem:units}(c) applied to $e$, and at $g'=1$ the lower bound
gives $e(\iota_jg,1)\ge\tfrac8{25}\cdot\tfrac13=\tfrac8{75}$ when $d_j(g,1)\ge1/3$. By
\cref{prop:ultraproduct}(c) some injective $\Theta$ from $D$ to some $\Ult(k,n,\omega)$ has $\Theta^*\rU=r$,
so $u_r$ is the distance of $\units\Theta$, a rank metric by \cref{lem:units}. As $i$ is additive,
$u_{i^*r}$ is the pullback of $u_r$ along the injective $\units i$, hence a rank metric; it gives the
distances of $h_j$, and injectivity of $\units i$ gives their uniqueness.
\end{proof}

Every homomorphism from the group $S$ of \cref{thm:B} to a hyperlinear group is trivial: its kernel is normal in the simple
group $S$ and not trivial, since hyperlinearity passes to subgroups and $S$ is not hyperlinear, so
the kernel is $S$.

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

@misc{clarelab2026math,
  author    = {{clareLab}},
  shorthand = {CLM26a},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, batch B0187 at commit 73c5ce72},
  year      = {2026},
  url       = {https://github.com/clareLab/math/tree/73c5ce7217517ccdb6ba9ffeeee58d86cfc373c3cde3151cf223ebc40b16da2f/batches/B0187}
}

@misc{clarelab2026mathB0190,
  author    = {{clareLab}},
  shorthand = {CLM26b},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, batch B0190 at commit 7252d9fc},
  year      = {2026},
  url       = {https://github.com/clareLab/math/tree/7252d9fc6460d8ef7cab0d83c63c8841ce0731c4301e68c9000f0a72d417ce47/batches/B0190}
}

@misc{clarelab2026mathB0191,
  author    = {{clareLab}},
  shorthand = {CLM26c},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, batch B0191 at commit 5265f72f},
  year      = {2026},
  url       = {https://github.com/clareLab/math/tree/5265f72f72bdddc594d884401b518dab64de0a1987fca18fdd310c7dfbbe6f91/batches/B0191}
}

@misc{clarelab2027mathB0202,
  author    = {{clareLab}},
  shorthand = {CLM27},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, batch B0202 at commit d4ff74f5},
  year      = {2027},
  url       = {https://github.com/clareLab/math/tree/d4ff74f5b84d4936cfd0dddfceaa3c5c5a3f5c5685e3ecd64f85950f5fdaf3a9/batches/B0202}
}

@misc{li2026math,
  author    = {Yifeng Li},
  title     = {{yifen9/math}},
  howpublished = {GitHub repository},
  year      = {2026},
  url       = {https://github.com/yifen9/math}
}

@online{bergman2020embedding,
  author = {Bergman, George M.},
  title = {{Some embedding results for associative algebras}},
  date = {2020-11-03},
  eprinttype = {arxiv},
  eprint = {2011.01448v1},
  version = {v1},
  url = {https://arxiv.org/pdf/2011.01448v1}
}

@online{alahmadi2017algebras,
  author = {Alahmadi, Adel and Alsulami, Hamed and Jain, S. K. and Zelmanov, Efim},
  title = {{Algebras and semigroups of locally subexponential growth}},
  date = {2017-03-25},
  eprinttype = {arxiv},
  eprint = {1703.08733v1},
  version = {v1},
  url = {https://arxiv.org/pdf/1703.08733v1}
}

@online{bokut2009grobner,
  author = {Bokut, L. A. and Chen, Yuqun and Mo, Qiuhui},
  title = {{Gr{\"o}bner--Shirshov bases and embeddings of algebras}},
  date = {2009-08-13},
  eprinttype = {arxiv},
  eprint = {0908.1992v1},
  version = {v1},
  url = {https://arxiv.org/pdf/0908.1992v1}
}

@thesis{cinel2024linearly,
  author = {Cinel, Cameron},
  title = {{Linearly Sofic Lie Algebras}},
  date = {2024},
  type = {phdthesis},
  institution = {University of California San Diego},
  location = {La Jolla, CA},
  url = {https://escholarship.org/content/qt3xv6n7z7/qt3xv6n7z7.pdf}
}

@online{ryan2026regular,
  author = {Ryan, Jack},
  title = {{Regular rank \(\mathbb Q\)-algebras without homomorphisms into characteristic-zero matrix ultraproducts}},
  date = {2026-12},
  version = {December 2026},
  organization = {rank-rings-char0},
  url = {https://raw.githubusercontent.com/jackryan225/rank-rings-char0/main/paper/rank_rings_char0.pdf}
}

@article{coulon2026infinite,
  author = {Coulon, R{\'e}mi and Fournier-Facio, Francesco},
  title = {{Infinite simple characteristic quotients}},
  date = {2026},
  journaltitle = {Journal de l'{\'E}cole polytechnique -- Math{\'e}matiques},
  volume = {13},
  pages = {1463--1481},
  doi = {10.5802/jep.352},
  eprinttype = {arxiv},
  eprint = {2312.11684v4},
  url = {https://jep.centre-mersenne.org/item/10.5802/jep.352.pdf}
}

@online{sauersml2026countable,
  author = {{SauersML}},
  title = {{Every countable group embeds in a finitely generated infinite simple group with property (T)}},
  date = {2026},
  organization = {SauersML, group-approximation},
  version = {8e2f9299},
  url = {https://github.com/SauersML/group-approximation/blob/8e2f9299d4cb989ef73d9c5829b2a20864b80dc0/research/countable-group-embeds-in-fg-simple-kazhdan-group.md}
}

@online{sauersml2026sofichost,
  author = {{SauersML}},
  title = {{Every finitely generated sofic group is a subgroup of an infinite finitely generated simple Kazhdan group that is \(\mathbb F_2\)-linear sofic}},
  date = {2026},
  organization = {SauersML, group-approximation},
  version = {8e2f9299},
  url = {https://github.com/SauersML/group-approximation/blob/8e2f9299d4cb989ef73d9c5829b2a20864b80dc0/research/sofic-groups-embed-in-simple-kazhdan-linear-sofic-groups.md}
}

@online{sauers2026lef,
  author = {{Sauers}},
  title = {{Infinite simple Kazhdan groups that are limits of finite simple groups}},
  date = {2026},
  organization = {SauersML, group-approximation},
  version = {8e2f9299},
  url = {https://github.com/SauersML/group-approximation/blob/8e2f9299d4cb989ef73d9c5829b2a20864b80dc0/simple_kazhdan_sofic_group.pdf}
}

@online{arzhantseva2012linear,
  author = {Arzhantseva, Goulnara and P{\u{a}}unescu, Liviu},
  title = {{Linear sofic groups and algebras}},
  date = {2012-12-30},
  eprinttype = {arxiv},
  eprint = {1212.6780v1},
  version = {v1},
  url = {https://arxiv.org/pdf/1212.6780v1}
}

@online{stolz2013properties,
  author = {Stolz, Abel},
  title = {{Properties of linearly sofic groups}},
  date = {2013-09-30},
  eprinttype = {arxiv},
  eprint = {1309.7830v1},
  version = {v1},
  url = {https://arxiv.org/pdf/1309.7830v1}
}

@online{sauersml2026simplefirst,
  author = {{SauersML}},
  title = {{Some infinite finitely generated simple group with property (T) is linear sofic over \(\mathbb F_2\) and neither sofic nor hyperlinear}},
  date = {2026-12-16},
  organization = {SauersML, group-approximation},
  version = {0f8a621d},
  url = {https://github.com/SauersML/group-approximation/blob/0f8a621da08869640266af4da708fe2599492d25/research/simple-kazhdan-linear-sofic-nonsofic-group.md}
}

@online{sauersml2026simple,
  author = {{SauersML}},
  title = {{Some infinite finitely generated simple group with property (T) is linear sofic over \(\mathbb F_2\) and not sofic}},
  date = {2026},
  organization = {SauersML, group-approximation},
  version = {8e2f9299},
  url = {https://github.com/SauersML/group-approximation/blob/8e2f9299d4cb989ef73d9c5829b2a20864b80dc0/research/simple-kazhdan-linear-sofic-nonsofic-group.md}
}

@online{kun2026nonsofic,
  author = {Kun, G{\'a}bor and Thom, Andreas},
  title = {{Nonsofic wreath products of residually finite groups}},
  date = {2026-08-20},
  eprinttype = {arxiv},
  eprint = {2608.06222v3},
  version = {v3},
  url = {https://arxiv.org/pdf/2608.06222v3}
}

@online{li2026dyadic,
  author = {Li, Yifeng},
  title = {{Dyadic examples of nonsofic linear sofic Kazhdan groups and a minor-count obstruction at generators}},
  date = {2026-12-27},
  version = {Hexagon 2612.10311v1},
  doi = {10.5281/zenodo.25698967},
  url = {https://hexagonmath.org/pdf/2612.10311v1}
}

@online{chaudkhari2026thompson,
  author = {Chaudkhari, Maksym and Juschenko, Kate and Muliarchyk, Kyrylo},
  title = {{Thompson's groups are sofic}},
  date = {2026-12-26},
  eprinttype = {arxiv},
  eprint = {2610.25415v2},
  eprintclass = {math.GR},
  url = {https://arxiv.org/pdf/2610.25415v2}
}

@online{sauer2026higher,
  author = {Sauer, Roman and Schesler, Eduard},
  title = {{Higher Brin--Thompson groups are Kazhdan}},
  date = {2026-10-10},
  eprinttype = {arxiv},
  eprint = {2610.09524v2},
  eprintclass = {math.GR},
  url = {https://arxiv.org/pdf/2610.09524v2},
  note = {Appendix A by Francesco Fournier-Facio}
}

@online{sauersml2026compression,
  author = {{SauersML}},
  title = {{If N is sofic and has a perfect compression pair, then \(\mathrm{EL}_m(\mathbb Z[N])\), \(m\ge 3\), is linear sofic over C but not sofic, and the same holds for \(\mathbb F_q[N]\) in characteristic p}},
  date = {2026},
  organization = {SauersML, group-approximation},
  version = {8e2f9299},
  url = {https://github.com/SauersML/group-approximation/blob/8e2f9299d4cb989ef73d9c5829b2a20864b80dc0/research/elementary-groups-over-sofic-group-rings-nonsofic.md}
}

@online{sauersml2026nonhyperlinear,
  author = {{SauersML}},
  title = {{If N has a perfect compression pair, then \(\mathrm{EL}_m(\mathbb Z[N])\) and \(\mathrm{EL}_m(\mathbb F_q[N])\), \(m\ge 3\), are not hyperlinear}},
  date = {2026},
  organization = {SauersML, group-approximation},
  version = {8e2f9299},
  url = {https://github.com/SauersML/group-approximation/blob/8e2f9299d4cb989ef73d9c5829b2a20864b80dc0/research/group-ring-elementary-groups-nonhyperlinear.md}
}

@online{ershov2009property,
  author = {Ershov, Mikhail and Jaikin-Zapirain, Andrei},
  title = {{Property (T) for noncommutative universal lattices}},
  date = {2009-12-21},
  eprinttype = {arxiv},
  eprint = {0809.4095v2},
  version = {v2},
  url = {https://arxiv.org/pdf/0809.4095v2}
}

@online{alekseev2026spectral,
  author = {Alekseev, Vadim and Liu, Jihao and Thom, Andreas},
  title = {{Spectral gap, internality of relative commutants, and non-hyperlinear groups}},
  date = {2026-12-21},
  eprinttype = {arxiv},
  eprint = {2609.37761v3},
  eprintclass = {math.GR},
  url = {https://arxiv.org/pdf/2609.37761v3}
}

@online{liu2026nonhyperlinear,
  author = {Liu, Jihao},
  title = {{Nonhyperlinear groups exist}},
  date = {2026-09-21},
  version = {4},
  url = {https://jihaoliu.org/ai-results/nonhyperlinear-groups-exist-2026-09-20.pdf}
}

@online{li2026picture,
  author = {Li, Yifeng},
  title = {{Soficity, linear soficity and finite quotients of picture products}},
  date = {2026-12-31},
  organization = {Zenodo},
  doi = {10.5281/zenodo.25829120},
  url = {https://doi.org/10.5281/zenodo.25829120}
}

@software{gao2026thomgame,
  author = {Gao, Minbo and Yu, Tianshi and Zhi, Lihong},
  title = {{ThomGame: Explicit linear system game formalization}},
  date = {2026-10-05},
  version = {71404168},
  url = {https://github.com/leanhnhe091221-boop/explicit-linear-system-game-formalization/tree/714041680d5a7125d0f475d63241e433fce65713}
}

@online{sauersml2026crossed,
  author = {{SauersML}},
  title = {{Free minimal crossed-product rings: rank models, linear soficity, and permutive rigidity}},
  date = {2026-09-13},
  organization = {SauersML, group-approximation},
  version = {8e2f9299},
  url = {https://github.com/SauersML/group-approximation/blob/8e2f9299d4cb989ef73d9c5829b2a20864b80dc0/research/artifacts/free-minimal-crossed-product-rings-and-permutive-rigidity-2026-09-13.md}
}

@online{jiang2026uniqueness,
  author = {Jiang, Baojie},
  title = {{Uniqueness of rank-metric completions of Bratteli systems}},
  date = {2026-09-11},
  eprinttype = {arxiv},
  eprint = {2609.12924v1},
  version = {v1},
  url = {https://arxiv.org/pdf/2609.12924v1}
}

@online{ara2019sylvester,
  author = {Ara, Pere and Claramunt, Joan},
  title = {{Sylvester matrix rank functions on crossed products}},
  date = {2019-02-18},
  eprinttype = {arxiv},
  eprint = {1902.06476v1},
  version = {v1},
  url = {https://arxiv.org/pdf/1902.06476v1}
}

@online{groupapproximation2026simplemodcentre,
  author = {{The group-approximation authors}},
  title = {{GroupApproximation, Pestov91, SimpleModCentre and WitnessAssembly}},
  date = {2026},
  organization = {SauersML, group-approximation},
  version = {8e2f9299},
  url = {https://github.com/SauersML/group-approximation/blob/8e2f9299d4cb989ef73d9c5829b2a20864b80dc0/GroupApproximation/Pestov91/SimpleModCentre.lean}
}

@online{sauersml2026half,
  author = {{SauersML}},
  title = {{Over every field, linear sofic approximations can be chosen with every nontrivial element at rank distance at least one half minus epsilon from the identity}},
  date = {2026}, organization = {SauersML, group-approximation},
  version = {8e2f9299},
  url = {https://github.com/SauersML/group-approximation/blob/8e2f9299d4cb989ef73d9c5829b2a20864b80dc0/research/linear-sofic-separation-one-half-over-every-field.md}
}

@online{sauersml2026cyclic,
  author = {{SauersML}},
  title = {{Over every field, a linear sofic group has approximations in which every element g has rank distance \(1-1/\operatorname{ord}(g)\) from the identity, as in the regular representation; so torsion-free linear sofic groups reach distance 1}},
  date = {2026}, organization = {SauersML, group-approximation},
  version = {8e2f9299},
  url = {https://github.com/SauersML/group-approximation/blob/8e2f9299d4cb989ef73d9c5829b2a20864b80dc0/research/linear-sofic-approximations-regular-on-cyclic-subgroups.md}
}

@software{clarelab2026b0062,
  author = {{clareLab}},
  shorthand = {CLB62},
  title = {Math, batch {B0062}, results {R0131} and {R0132}},
  date = {2026}, version = {28c246b0},
  url = {https://github.com/clareLab/math/blob/28c246b0/batches/B0062/B0062/Main.lean}
}

@software{burton2026hns,
  author = {Burton, Peter},
  title = {A countable group that is hyperlinear and not sofic},
  date = {2026}, version = {5aab8250},
  url = {https://github.com/peterburton1728/hyperlinear-not-sofic/blob/5aab82506f6a044e7034a625f7701a721e1283b5/lean/HNS/Criterion.lean}
}

@software{openai2026tenproofs,
  author = {{OpenAI}},
  title = {Ten proofs: NonSoficGroup.lean},
  date = {2026}, version = {94bc0feb},
  url = {https://github.com/openai/ten-proofs/blob/94bc0feb6a9ff12c7d31d6de640a725c9d43d2b6/NonSoficGroup.lean}
}

@software{groupapproximation2026ga,
  author = {{The group-approximation authors}},
  title = {GroupApproximation},
  date = {2026}, version = {b4cbab68},
  url = {https://github.com/SauersML/group-approximation/tree/b4cbab68177c23556f0db49f8a45a431729f6e23/GroupApproximation}
}

@software{groupapproximation2026free,
  author = {{The group-approximation authors}},
  title = {GroupApproximation: Free groups are residually finite, hence sofic},
  date = {2026}, version = {3f71a3a5},
  url = {https://github.com/SauersML/group-approximation/blob/3f71a3a50735aa2e0557e087760fb2bde109d95b/GroupApproximation/Sofic/FreeGroupResiduallyFinite.lean}
}

@article{bartholdi2014imbeddings,
  author = {Bartholdi, Laurent and Erschler, Anna},
  title = {{Imbeddings into groups of intermediate growth}},
  date = {2014}, journaltitle = {Groups, Geometry, and Dynamics},
  volume = {8}, number = {3}, pages = {605--620},
  doi = {10.4171/GGD/241}, url = {https://ems.press/content/serial-article-files/29704}
}

@article{omeara1989identity,
  author = {O'Meara, K. C. and Vinsonhaler, C. I. and Wickless, W. J.},
  title = {{Identity-preserving embeddings of countable rings into 2-generator rings}},
  journaltitle = {Rocky Mountain Journal of Mathematics},
  volume = {19},
  number = {4},
  date = {1989},
  pages = {1095--1106},
  doi = {10.1216/RMJ-1989-19-4-1095}
}

@online{sauersml2026envelopes,
  author = {{SauersML}},
  title = {{sk-measured-subshift: rank envelopes for sofic groups without a measured free minimal subshift}},
  date = {2026-09-13},
  organization = {SauersML, group-approximation},
  version = {8e2f9299},
  url = {https://github.com/SauersML/group-approximation/blob/8e2f9299d4cb989ef73d9c5829b2a20864b80dc0/research/artifacts/sk-measured-subshift-lamplighter-rank-envelopes-2026-09-13.md}
}

@online{mallahikarai2021optimal,
  author = {Mallahi-Karai, Keivan and Mohammadi Yekta, Maryam},
  title = {{Optimal linear sofic approximations of countable groups}},
  date = {2024-12-03},
  eprinttype = {arxiv},
  eprint = {2112.10111v3},
  version = {v3},
  doi = {10.1017/S0017089524000351},
  url = {https://arxiv.org/pdf/2112.10111v3}
}

@online{sauersml2026pair,
  author = {{SauersML}},
  title = {{Some finitely generated perfect sofic group N contains a finitely generated subgroup C that is infranormal, normally generates N, and has a non-normal centralizer}},
  date = {2026},
  organization = {SauersML, group-approximation},
  version = {8e2f9299},
  url = {https://github.com/SauersML/group-approximation/blob/8e2f9299d4cb989ef73d9c5829b2a20864b80dc0/research/sofic-group-with-a-perfect-compression-pair.md}
}

@online{sauersml2026compressionproof,
  author = {{SauersML}},
  title = {{Conjugation by scalar matrices n.1 turns the compression pair in N into a Kazhdan compression pair in \(\mathrm{EL}_m\) of the group ring; permutation models of N give rank models of the ring}},
  date = {2026},
  organization = {SauersML, group-approximation},
  version = {8e2f9299},
  url = {https://github.com/SauersML/group-approximation/blob/8e2f9299d4cb989ef73d9c5829b2a20864b80dc0/research/elementary-groups-over-sofic-group-rings-proof.md}
}

@article{bleak2017infinite,
  author = {Bleak, Collin and Quick, Martyn},
  title = {{The infinite simple group V of Richard J. Thompson: presentations by permutations}},
  journaltitle = {Groups, Geometry, and Dynamics},
  volume = {11},
  number = {4},
  date = {2017},
  pages = {1401--1436},
  doi = {10.4171/GGD/433}
}

@online{sauersml2026everychar,
  author = {{SauersML}},
  title = {{There is one sofic group \(N\) such that \(\mathrm{EL}_3(\mathbb Z[N])\) is linear sofic over \(\mathbb C\), \(\mathrm{EL}_3(\mathbb F_p[N])\) is linear sofic over \(\mathbb F_p\) for every prime \(p\), and all of them are Kazhdan groups that are not sofic}},
  date = {2026-12-16},
  organization = {SauersML, group-approximation},
  version = {b436f3bf},
  url = {https://github.com/SauersML/group-approximation/blob/b436f3bf361791cd2b2574137ab21072b20099ab/research/linear-sofic-nonsofic-in-every-characteristic.md}
}

@software{clarelab2026linear,
  author = {{clareLab}},
  shorthand = {CLL62},
  title = {Math, batch {B0191}, file {B0062/Linear/Main.lean}, theorem {isLinearSofic\_elementaryGroup}},
  date = {2026}, version = {5265f72f},
  note = {The same file is shipped unchanged in batch {B0190} at commit 7252d9fc},
  url = {https://github.com/clareLab/math/blob/5265f72f72bdddc594d884401b518dab64de0a1987fca18fdd310c7dfbbe6f91/batches/B0191/B0062/Linear/Main.lean#L201}
}

@online{sauersml2026wall,
  author = {{SauersML}},
  title = {The relative wall is exactly compressor growth of a relative commutant},
  organization = {SauersML, group-approximation},
  date = {2026-08-14},
  version = {c94e03341090241e878254abe484db3b1b1b9ef9},
  note = {Revision of 19 August 2026},
  url = {https://github.com/SauersML/group-approximation/blob/c94e03341090241e878254abe484db3b1b1b9ef9/notes/TRUE_RELATIVE_WALL_IS_COMMUTANT_GROWTH.md}
}

@online{sauersml2026round,
  author = {{SauersML}},
  title = {Round the compression projection in the finite-dimensional commutant},
  organization = {SauersML, group-approximation},
  date = {2026-08-31},
  version = {9dfac4dc4ffd5385a4ddb2dde33d3ccf6de83872},
  url = {https://github.com/SauersML/group-approximation/blob/9dfac4dc4ffd5385a4ddb2dde33d3ccf6de83872/research/tfd-compression-flexible-reduction-proof.md}
}

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. The declarations lie in four batches of the repository clareLab/math and in four
Lake projects of \cite{li2026math}: batch \texttt{B0187} \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}} with the project
\texttt{papers/P0067/lean} (library \texttt{P0067}), batch \texttt{B0190} \cite{clarelab2026mathB0190} at commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}} with the project
\texttt{papers/P0067/lean-joint} (library \texttt{P0067Joint}), batch \texttt{B0191} \cite{clarelab2026mathB0191} at commit
\href{https://github.com/clareLab/math/tree/\revC}{\texttt{\StrLeft{\revC}{8}}} with the project
\texttt{papers/P0067/lean-hyper} (library \texttt{P0067Hyper}), and batch \texttt{B0202} \cite{clarelab2027mathB0202} at
commit \href{https://github.com/clareLab/math/tree/\revD}{\texttt{\StrLeft{\revD}{8}}} with the project
\texttt{papers/P0067/lean-sharp} (library \texttt{P0067Sharp}); each project requires its batch.
\Cref{thm:A,thm:C,thm:D} are the results \texttt{R0491}, \texttt{R0492}, \texttt{R0493} of batch
\texttt{B0187}, the sentences of \cref{thm:C} beginning with ``Moreover'' and ``Every quotient sofic'' are \texttt{cor\_cinel\_unital},
\texttt{cor\_cinel\_nonunital}, \texttt{cor\_cinel\_quotient\_unital} and
\texttt{cor\_cinel\_quotient\_nonunital} of \texttt{P0067}, and \cref{prop:F-constants} is the second conjunct
\texttt{R0494.2}. \Cref{prop:G} is the conjunct \texttt{R0509.2.1} of batch \texttt{B0190}, and the
joint step of \cref{sec:joint-J} is \texttt{R0509.1}. \Cref{thm:E} is
the result \texttt{R0510} of batch \texttt{B0191}, and \cref{thm:B} is the first conjunct
\texttt{R0511.1} with the consequences \texttt{cor\_targetLinearSofic},
\texttt{cor\_targetSeparation} and \texttt{cor\_unitMetrics} of \texttt{P0067Hyper}. The result
\texttt{R0495} and the first conjunct of \texttt{R0494} are the consequences of \cref{thm:B} that
keep only $D$, $r$, $f_j$, $B$, $i$, $b$, and only $S$, $e$, $\iota_j$, respectively.
\Cref{thm:projection-improvement} is the conjunction of the first two conjuncts \texttt{R0553.1} and
\texttt{R0553.2.1} of batch \texttt{B0202} (\texttt{thm\_projectionImprovement} and \texttt{thm\_kazhdanImprovement} of
\texttt{P0067Sharp}), \cref{prop:projection-sharpness} is the conjunction of \texttt{R0553.2.2.1} and \texttt{R0553.2.2.2}
(\texttt{thm\_representationImprovement}, with the printed form \texttt{cor\_representationImprovement} of its first
assertion, and \texttt{thm\_optimalConstant}), and \cref{thm:tuple-improvement} is \texttt{R0554}
(\texttt{thm\_tupleImprovement}). The claims after the proof of \cref{thm:projection-improvement} are
\texttt{cor\_uniformImprovement}, \texttt{cor\_restrictedImprovement} and \texttt{cor\_commonTest} of \texttt{P0067Sharp},
the premise of the last given by \texttt{thm\_unitaryApproximation} of \texttt{P0067Hyper}; the lower bound $2$ for
uniform coefficients is \texttt{cor\_sharpCoefficient}, and for tuples \texttt{cor\_tupleCoefficient}.

The first component of a path names its batch or project. A path \texttt{B0187/}\dots,
\texttt{B0190/}\dots{} or \texttt{B0191/}\dots{} denotes the file of that path below
\path{batches/B0187}, \path{batches/B0190} or \path{batches/B0191} of the repository at the commit
given above, the commit of the tag of the same name. A path \texttt{B0202/}\dots{} denotes the file
of that path below \path{batches/B0202} of the repository at commit \texttt{\StrLeft{\revD}{8}}. A path
\texttt{P0067/}\dots, \texttt{P0067Joint/}\dots, \texttt{P0067Hyper/}\dots{} or
\texttt{P0067Sharp/}\dots{} denotes the file of that path in the project \texttt{papers/P0067/lean},
\texttt{papers/P0067/lean-joint}, \texttt{papers/P0067/lean-hyper} or
\texttt{papers/P0067/lean-sharp} of \cite{li2026math}. The table ordinarily gives the final component
of a declaration name. Its full name is obtained using the namespace in force at the declaration in
the indicated file.

A path beginning with \texttt{B0062/}, \texttt{GroupApproximation/}, \texttt{NonSoficSlice/} or
\texttt{HNS/} denotes the file of that path below \path{batches/B0191} at commit
\texttt{\StrLeft{\revC}{8}}. These files are unchanged copies: the files of the same paths below
\path{batches/B0190} and, where present, below \path{batches/B0187} have the same content. The
directories \texttt{B0062/} contain files of batch \texttt{B0062} of the same repository; the
directories \texttt{GroupApproximation/}, \texttt{NonSoficSlice/} and \texttt{HNS/} contain
libraries of the group-approximation authors, of OpenAI and of Peter Burton, distributed with these
batches under the Apache License~2.0 together with their provenance records. Batch \texttt{B0190}
contains unchanged copies of $83$ of the modules of batch \texttt{B0187} and of $30$ modules of
batch \texttt{B0062}, the subsets on which its proofs depend; batch \texttt{B0191} contains
unchanged copies of the same modules and of the modules of batch \texttt{B0190} other than
\path{Verify.lean}. Declarations of batch \texttt{B0187} are always cited at their files below
\path{batches/B0187}, and those of batch \texttt{B0190} at their files below \path{batches/B0190}.
Batch \texttt{B0202} contains unchanged copies of $25$ modules of batch \texttt{B0191}, below \path{batches/B0202/B0191},
and, restricted to the same imports, of files of the directories \texttt{B0062/}, \texttt{GroupApproximation/} and
\texttt{NonSoficSlice/} of batch \texttt{B0191}, as its notice states; the project \texttt{papers/P0067/lean-sharp} uses
these copies and does not require batch \texttt{B0191}. Declarations of batch \texttt{B0191} are cited at their files
below \path{batches/B0191} also in this case.

\input{leanmap}

\end{document}